\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=29mm,top=27mm,bottom=28mm,headheight=14pt,footskip=22pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage{xcolor}
\usepackage[bottom,flushmargin]{footmisc}
\definecolor{ink}{RGB}{22,60,96}
\usepackage[unicode,pdfauthor={Weijia Wang and Hao Zhang},colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Arithmetic intersections and theta lifts on Bianchi threefolds}]{hyperref}
\usepackage{bookmark}
\bookmarksetup{depth=2,open,openlevel=0}
\allowdisplaybreaks[1]
\newcommand{\HH}{\mathbb H}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\OO}{\mathcal O}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathop{}\!\mathrm d}
\newcommand{\ve}{\mathfrak e}
\newcommand{\cF}{\mathcal F}
\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\FP}{\operatorname{FP}}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\mat}[4]{\left(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\right)}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\length}{\operatorname{length}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Diff}{\operatorname{Diff}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\makeatletter
\newcommand{\firstpageaddresses}{%
  \begingroup
    \def\author##1{}%
    \def\address##1##2{\def\contactname{##1}\def\affiliation{##2}}%
    \def\email##1##2{%
      \@footnotetext{\rule{0pt}{11pt}\textsc{\contactname}%
        \quad\href{mailto:##2}{\nolinkurl{##2}}%
        \newline\affiliation}}%
    \addresses
  \endgroup
  \global\let\addresses\@empty}
\g@addto@macro\@adminfootnotes{\firstpageaddresses}
\makeatother

\title[Arithmetic intersections on Bianchi threefolds]{Arithmetic intersections and theta lifts\\
on Bianchi threefolds}

\author{Weijia Wang}
\address[Weijia Wang]{School of Mathematics, Shandong University,
  Jinan, Shandong 250100, P. R. China}
\email{weijiawang@sdu.edu.cn}

\author{Hao Zhang}
\address[Hao Zhang]{School of Mathematics, Hunan University,
  Changsha, Hunan 410082, P. R. China}
\email{zhanghaomath@hnu.edu.cn}


\begin{document}

\begin{abstract}
A point of a Bianchi threefold determines a Hermitian metric on a
rank two lattice. We recover a weight one theta lift from the
arithmetic intersections of its saturated lines. Its normalised traces over definite
binary Hermitian forms are the positive coefficients of a weight one
incoherent Eisenstein derivative. At a finite prime we compute the intersection
lengths from the integral equation of a horosphere and evaluate the
local series, including at ramified primes above two. For a closed
geodesic and a family of planes we express the arithmetic intersection
as a finite sum of Fourier coefficients of theta periods on the
geodesic. The transverse product of rational cycles is associative
and satisfies the projection formula for finite covers. With the
metric of the defining equations the triple intersection degrees at
points of fixed norm and class occur in Siegel theta series of
weight $3/2$. A regularised Green pairing on the
threefold gives the arithmetic trace by pairing the lift with a
point Green function. Its self-pairing determines the stable
Faltings height of a CM elliptic curve.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}

Let $F$ be an imaginary quadratic field of discriminant $D$, with
ring of integers $\OO$, class number $h_D$ and $w_D$ units.
We study arithmetic intersections on the real threefold
\[
 Y=\Gamma\backslash\HH_3,\qquad
 \Gamma=\mathrm{PSL}_2(\OO),\qquad
 P=(z,t)\in\CC\times\RR_{>0},\quad z=x+\ii y .
\]
We use the orbifold convention and the hyperbolic metric
$(|\dd z|^2+\dd t^2)/t^2$, with Laplace operator
$\mathcal L_3=t^2(4\partial_z\partial_{\bar z}+\partial_t^2)
-t\partial_t$. On Hilbert modular surfaces Bruinier, Burgos Gil and K\"uhn \cite{BBK} relate
arithmetic intersections and Faltings heights to derivatives of
Eisenstein series. The space $\HH_3$ has odd real dimension. In
particular $Y$ has no complex structure on which to base the
usual theory of Green currents on an arithmetic variety. We use
the integral lattices carried by $Y$. Their incidence maps give
lengths at finite primes, and the hyperbolic metric supplies the
terms at infinity. The resulting pairings are defined for rational
linear cycles with their integral data. An individual local term
may depend on the relative position of two lifts. We specify the
simultaneous orbits or periods over which it is summed on $Y$.

For the cohomological
intersection numbers of special cycles on hyperbolic manifolds
see Funke and Millson \cite{FM}. Christensen \cite{Chr} studies
the linking numbers of geodesics by integrating a theta form
over a bounding surface. The finite terms here measure
coincidence and failure of saturation in the integral lattices.

A lift of $P$ gives $\OO^2$ the determinant-one Hermitian metric
\begin{equation}\label{eq:herm}
 \|w\|_P^2=w^*B_P^{-1}w
    =\frac{|a-bz|^2+|b|^2t^2}{t},
 \qquad w=\binom ab,\qquad
 B_P=\frac1t\mat{|z|^2+t^2}z{\bar z}1 .
\end{equation}
For a line $L=Fw$ put $L_{\OO}=L\cap\OO^2$ and
\[
 H_P(L)=\frac{\|w\|_P^2}{N(a\OO+b\OO)},\qquad
 h_P(L)=\tfrac12\log H_P(L).
\]
For distinct lines $L,L'$ let $C(L,L')$ be the geodesic with
these ends. Their arithmetic intersection at $P$ is
\begin{equation}\label{eq:linepair}
 I_P(L,L')=
 \frac12\sum_{\mathfrak p}
 \length_{\OO_{\mathfrak p}}
 \left(\frac{\OO^2}{L_{\OO}+L'_{\OO}}\right)_{\mathfrak p}
 \log N\mathfrak p+\log\cosh d(P,C(L,L')) ,
\end{equation}
where $d$ is hyperbolic distance. For $L=L'$ take the normalised
Arakelov degree of $\operatorname{Hom}(L_{\OO},\OO^2/L_{\OO})$.
The lines are marked on the universal cover. Simultaneous
translation of the point and the lines leaves the pairing unchanged.

Write $\tau=u+\ii v$, $q=e(\tau)$ and $e(a)=e^{2\pi\ii a}$. Take
the even lattice of signature $(3,1)$
\[
 M_1=\left\{\mat a{\nu}{\bar\nu}c :
              a,c\in\ZZ,\ \nu\in\OO\right\},
 \qquad Q(X)=-\det X,\qquad (X,X)=2Q(X).
\]
As in \cite{SWZZ,BG} put $K_1=\OO$ with the norm form. Let
$E_{K_1}$ be the Eisenstein part of its theta series with constant
term $\ve_0$. We normalise the theta lift by \eqref{eq:lift} and
write
\[
 \mathcal H(P)=\Phi_{M_1,1}(E_{K_1})(P),\qquad
 U(P,s)=\sum_{L\in\mathbf P^1(F)}H_P(L)^{-s}\qquad(\Re s>2).
\]

\begin{theorem}\label{thm:intrinsic}
For all lines $L,L'$ we have $I_P(L,L')=h_P(L)+h_P(L')$.
The series $U(P,s)$ continues meromorphically, vanishes at $s=1$
and satisfies
\begin{equation}\label{eq:intheight}
 \mathcal H(P)=\tfrac14 U'(P,1)
   =-\frac{H_P(L')}{2}
       \left.\sum_L I_P(L,L')e^{-2s I_P(L,L')}\right|_{s=1} .
\end{equation}
The last value is taken by continuation. The lift is smooth on
$Y$ and satisfies $(\mathcal L_3+1)\mathcal H=0$. In the coordinates of \eqref{eq:onegenus} its constant term
at every cusp is
\begin{equation}\label{eq:heightconstant}
 \mathcal H_0(t)=t\left(h_{\rm Fal}^*(E)+
       \frac14\left(\log\frac{t^2}{4\pi}+\gamma_{\rm E}\right)\right).
\end{equation}
Here $E$ is any elliptic curve with CM by $\OO$ and the height is
normalised as in \cite[(10.82)]{KRYH}.
\end{theorem}

The second formula in \eqref{eq:intheight} is independent of
the auxiliary line $L'$. The variable $P$ runs over the whole
threefold. In particular \eqref{eq:heightconstant} computes a
height from the boundary values of a function on $Y$.

Put $d_F=|D|$, $\mathfrak d=\sqrt D\,\OO$ and
$D_{M_1}=M_1'/M_1=\mathfrak d^{-1}/\OO$, using the upper
off-diagonal entry. For $\mu\in D_{M_1}$ and $0<m\in\ZZ-Q(\mu)$
write
\begin{equation}\label{eq:cycle}
 Z(m,\mu)=\sum_{\substack{X\in\Gamma\backslash(M_1+\mu)\\
                               Q(X)=-m}}
       \frac{[P_X]}{|\Gamma_X|},
 \qquad P_X=\left(\frac{\nu}{c},\frac{\sqrt m}{|c|}\right),
 \qquad X=\mat a{\nu}{\bar\nu}c .
\end{equation}
Both signs are counted whenever they belong to the same coset.
Write $Z(m,\mu)(f)$ for evaluation on a function $f$.
Let $\chi_D$ be the quadratic character of $F$, and
$R_F(j)$ the number of integral ideals of norm $j$. Put
\[
 N=d_Fm,\qquad
 \Diff(m)=\{\ell<\infty:(-m,D)_\ell=-1\},
\]
where $(\,\cdot\,,\,\cdot\,)_\ell$ denotes the Hilbert symbol.
The integer $N$ is positive.

\begin{theorem}\label{thm:degree}
Let $A_\mu(m)=-8\pi Z(m,\mu)(\mathcal H)/\sqrt{d_Fm}$.
These are the positive Fourier coefficients of the harmonic
Maass form of weight one
\begin{equation}\label{eq:weightone}
 -\frac{2h_D}{w_D}\,\mathcal E_{K_1}(\tau)
      \quad\text{of type }\overline\rho_{M_1},
\end{equation}
where $\mathcal E_{K_1}$ is the incoherent Eisenstein derivative
of \eqref{eq:incoherent}. If $\Diff(m)$ has more than one
element, $A_\mu(m)=0$. If $\Diff(m)=\{\ell\}$, then
\begin{equation}\label{eq:finitemain}
 A_\mu(m)=2^{1+\#\{p\mid\gcd(N,d_F):p\ne\ell\}}\,
           \nu_\ell(m) R_F(N/\ell)\log\ell ,
\end{equation}
where $\nu_\ell(m)=(\ord_\ell N+1)/2$ at an inert prime
and $\nu_\ell(m)=\ord_\ell N$ at a ramified prime.
\end{theorem}

The local calculation concerns the intersection of $X$ with
a primitive isotropic vector $Y_L$ at a cusp. The length at
$\ell$ is $\ord_\ell |(X,Y_L)|$. Summation with the stabiliser
weights in \eqref{eq:cycle} leads to the congruence
$|\nu|^2+m\equiv0\bmod b$ on the horosphere, where
$b=|(X,Y_L)|$. After removal of the Euler factors independent
of $m$, the derivative at $s=1$ is supported at the obstructing
prime. This distinction between the individual lengths and
their regularised sum is essential in \eqref{eq:finitemain}.
For odd $D$ the formula also recovers the degrees of special
endomorphisms in \cite{Ehlen}. The computation on $Y$ includes
even $D$.

In the interior the determinant pairing in
Theorem~\ref{thm:detpair} treats points, geodesics and planes
in the same way. For two skew geodesics its real term is
$-\log(\sinh a\,|\sin\theta|)$, where $a$ is their distance
and $\theta$ is the angle after parallel transport.
For transverse intersections these local contributions
give an associative product of cycles on $Y$ satisfying
the projection formula for finite covers
(Theorem~\ref{thm:product}). Three independent planes meeting
at a point determine a primitive negative line in $M_1'$.
A fourth plane
cuts this line at finite primes. Proposition~\ref{prop:four}
gives the contribution of the failure of saturation and proves
independence of the order of intersection. The same length
is the Euler characteristic of the derived intersection of the
linear equations (Proposition~\ref{prop:koszul}). If we fix the norm
and class of the primitive generator and use the metrics
of the linear equations, the degrees of the triple products
are coefficients of Siegel theta series
of weight $3/2$ (Theorem~\ref{thm:frame}).

There is a finite intersection formula on a closed geodesic.
Let $U\subset M_1\otimes\QQ$ be a rational plane of signature
$(1,1)$ and $C$ the geodesic of its negative lines, parametrised
over one period of a nontrivial translation $\gamma\in\Gamma$ preserving
$U$. For a positive integer $n$, let $D(n)$ be the family
of planes perpendicular to $\lambda\in M_1$ of norm $n$,
identifying the two signs. Count the isolated intersections
along $C$ with their branches. Put $U_{\ZZ}=U\cap M_1'$ and
write $\lambda_U$ for orthogonal projection onto $U$. Let
$N_C(n,r;k)$ count the intersections satisfying
\[
 Q(\lambda_U)=r,\qquad (U_{\ZZ},\lambda)\subset k\ZZ .
\]
We weigh each branch by the logarithm of the positive generator
of $(U_{\ZZ},\lambda)$ minus the logarithm of the sine of the
crossing angle. Denote the sum by $\widehat I(C,D(n))$.

\begin{theorem}\label{thm:geodesic}
For $n>0$ one has
\begin{equation}\label{eq:geomain}
 \widehat I(C,D(n))=
 \sum_{0<r\le n}\left(
  \tfrac12\log(n/r)N_C(n,r;1)+
  \sum_{\ell\ {\rm prime}}\sum_{a\ge1}
                   N_C(n,r;\ell^a)\log\ell\right).
\end{equation}
Only finitely many terms occur. The numbers $N_C(n,r;k)$
are Fourier coefficients, after removal of the Bessel factor
in \eqref{eq:periodfourier}, of theta periods of weights
$(0,1)$ in two variables. For $k=1$ the diagonal restriction of the period
is half the integral of the zero component of the Bianchi
theta kernel along $C$.
\end{theorem}

Over $\QQ(\ii)$ Proposition~\ref{prop:gauss} gives a
convolution of ideal counts in $\QQ(\sqrt2)$ and representation
numbers of $x^2+2y^2$. For example, the period of
$\gamma=\ii\mat1{1+\ii}{1-\ii}1$ meets seven branches of
$D(1)$. The finite sum is $\log 2$ and the real sum is
$5\log 2$. Passing to the full stabiliser gives $3\log 2$
for the unoriented geodesic on the orbifold.

There is an integral pairing on $Y$ which realises the
arithmetic degrees of Theorem~\ref{thm:degree}. We use the
point Green function $\Phi_{m,\mu}(P,s)$ of
\eqref{eq:pointgreen}, continued to $s=1/2$ as in
\cite[Theorem~1.1]{BG}. Let $Y_{\epsilon,T}$ be
obtained by removing balls of radius $\epsilon$ at the
singularities of the two functions and cutting the cusps at
height $T$. Denote the union of the upper boundaries by
$\partial_TY$. For the hyperbolic metric and the cusp coordinates
\eqref{eq:onegenus} put
\begin{equation}\label{eq:energy}
 \pair fg_Y=\frac1{4\pi}\FP_{\epsilon,T}
 \left(\int_{Y_{\epsilon,T}}
       \big(\nabla f\cdot\nabla g-fg\big)\dd\vol
         -\int_{\partial_TY}fg\,\dd\operatorname{area}\right).
\end{equation}
Here $\FP_{\epsilon,T}$ keeps the term independent of the
two cutoffs and their logarithms. Appendix~\ref{app:boundary}
computes it at a common pole and at each cusp. We use
$\CT_{r=0}$ for the Laurent constant of a meromorphic
continuation in $r$.

\begin{theorem}\label{thm:energy}
The symmetric pairing \eqref{eq:energy} satisfies
\begin{align*}
 \pair{\mathcal H}{\Phi_{m,\mu}(\cdot,1/2)}_Y
       &=Z(m,\mu)(\mathcal H)
         =-\frac{\sqrt{d_Fm}}{8\pi}A_\mu(m),\\
 \pair{\mathcal H}{\mathcal H}_Y
       &=\frac{h_D\sqrt{d_F}}{8\pi w_D}
           \left(h_{\rm Fal}^*(E)+
                \frac{\gamma_{\rm E}-\log(4\pi)}4\right).
\end{align*}
On two point Green functions it gives their mutual evaluation
with the poles removed, including at common points.
\end{theorem}

For example, the transverse product of three copies of
$D(1)$ over $\QQ(\ii)$ gives a zero-cycle of mass $31/2$.
It is supported on four points of the quotient.
In \eqref{eq:cube} and \eqref{eq:cubegreen} we compute its
decomposition into point cycles and evaluate the Green
pairing, which involves $\log2$ and $\log3$. For the mixed
product $D(1)\cdot D(1)\cdot D(2)$ the finite contribution
is $\tfrac12\log2$, supported at a single point.

The period of the point Green function over a plane has a
different form. Theorem~\ref{thm:period} expresses it by
the Bianchi lift attached to a weakly holomorphic shadow
and computes the regularised sum of the finite intersection
terms. For two distinct rational points the central kernel
is the exponential of the real intersection term. The finite
correction is the index of the generators in their geodesic
lattice. Proposition~\ref{prop:pointpair} gives the symmetric
Green pairing on $Y$, including the finite part at a common
point.

\par\bigskip
\noindent\begin{minipage}{\linewidth}
\textbf{Disclosure of AI}\par\smallskip
The authors conceived this project and developed both its main
ideas and its methods at least a year before generative AI came
into widespread use. By then, the authors had devised the proof
strategies and decided how to carry out each computation. The
authors relied on ChatGPT Astra~6.3 to work out the
details of the proofs, perform the calculations and write the
manuscript. The authors take full responsibility for the mathematical
content of this paper and will refine the exposition in a future revision.
\end{minipage}
\par

\section{Rational cycles and their arithmetic intersections}\label{sec:cycles}

We take the Hermitian lattice $M_1$ and the action of the
Bianchi group from Shi, Wang, Zhang and Zhang~\cite[\S\S2--3]{SWZZ}.

\subsection{The Hermitian lattice and its lines}

The action on Hermitian matrices is
$g\cdot X=gXg^*/|\det g|$ for $g\in\mathrm{GL}_2(\CC)$.
The negative line of $P$ is spanned by $B_P$. Its orthogonal
complement is denoted by $v_1^+$ and the line by $v_1^-$.
For $X=\mat a{\nu}{\bar\nu}c$ we have
\begin{equation}\label{eq:coords}
 x_4(X,P)=-\frac{(X,B_P)}{\sqrt2}
   =\frac{a-\tr(\nu\bar z)+c(|z|^2+t^2)}{\sqrt2\,t},
 \qquad Q(X_{v_1^-})=-\tfrac12 x_4(X,P)^2 .
\end{equation}
Here $\tr(\alpha)=\alpha+\bar\alpha$ for $\alpha\in\CC$.
The hyperbolic distance satisfies
$2\cosh d(P,P')=\tr(B_{P'}^{-1}B_P)$, with matrix trace
on the right. In particular
\begin{equation}\label{eq:major}
 Q(X_{v_1^+})=m\sinh^2d(P,P_X)\qquad(Q(X)=-m<0).
\end{equation}
The majorant $Q(X)+x_4(X,P)^2$ is positive definite.

The action of $\SL(\OO)$ on the fibres $\OO^2$ respects
\eqref{eq:herm}. The central sign acts trivially on lines,
on their normal bundles and on Hermitian matrices. We may
therefore work with $\SL(\OO)$ on vectors and with $\Gamma$
on all the cycles below. We use the conjugate metric at
the other embedding of $F$ and divide Arakelov degrees \cite{GS} by
$[F:\QQ]=2$. For $w=(a,b)^{\rm t}$ and
$\mathfrak a=a\OO+b\OO$ we have $L_{\OO}=\mathfrak a^{-1}w$.
Thus $h_P(L)$ is the negative of the normalised degree of
$L_{\OO}$ with its induced metric.

\begin{proof}[Proof of the line formula in Theorem~\ref{thm:intrinsic}]
Let $w,w'$ generate distinct lines and let $\mathfrak a,\mathfrak a'$
be their coordinate ideals. The image of the determinant map
on $L_{\OO}\otimes L'_{\OO}$ is
$\det(w,w')(\mathfrak a\mathfrak a')^{-1}$. Over each local ring
its order is the length in \eqref{eq:linepair}, by elementary
divisors. If $\alpha$ is the Hermitian angle, then
\[
 \sin\alpha=\frac{|\det(w,w')|}{\|w\|_P\|w'\|_P}
            =\frac1{\cosh d(P,C(L,L'))}.
\]
For the second equality carry the two ends to $\infty$ and
$0$ by an isometry. Both sides then equal
$t/(|z|^2+t^2)^{1/2}$, by minimising the distance to the
vertical axis. Adding the finite term and $-\log\sin\alpha$
gives $h_P(L)+h_P(L')$.

For $L=L'$ the quotient metric identifies
$\OO^2/L_{\OO}$ isometrically with
$\det(\OO^2)\otimes L_{\OO}^\vee$. The determinant has
degree zero, so the normal bundle has normalised degree
$2h_P(L)$. This proves the formula also on the diagonal.
\end{proof}

For a fixed lift of $P$ extend $I_P$ bilinearly to finite
real sums of lines. For two such sums $A,B$ one obtains
\[
 I_P(A,B)=\deg(A)h_P(B)+\deg(B)h_P(A).
\]
In particular it vanishes on pairs of degree zero. For four
distinct ends this is the product formula for their cross
ratio. The finite and real terms in
\eqref{eq:linepair} can both be nonzero.

A line also determines a primitive isotropic vector
\begin{equation}\label{eq:light}
 Y_L=\frac{ww^*}{N\mathfrak a}\in M_1,\qquad
              H_P(L)=-(B_P,Y_L).
\end{equation}
In fact $\mathfrak a\bar{\mathfrak a}=N\mathfrak a\,\OO$,
so the entries are integral and generate the unit ideal.
Every positive semidefinite rational matrix of rank one is a
positive rational multiple of the matrix attached to its
image line. This proves that the nonzero isotropic vectors of
$M_1$ are exactly $\pm jY_L$ with $j\ge1$. For a definite
$X\in M_1'$ of determinant $m$,
\begin{equation}\label{eq:contact}
 b=|(X,Y_L)|\in\ZZ_{>0},\qquad
 H_{P_X}(L)=b/\sqrt m,\qquad
 2h_{P_X}(L)=\sum_\ell\ord_\ell b\log\ell-\tfrac12\log m .
\end{equation}
The equation $-(B_P,Y_L)=b/\sqrt m$ defines a horosphere.
At the end $\infty$ it reads $t=\sqrt m/b$.

\subsection{Geodesic planes and the degree on a negative line}

A vector $\lambda\in M_1$ of positive norm defines a plane
$D_\lambda$ by $(B_P,\lambda)=0$. Write $\sigma_\lambda$
for signed distance with
\begin{equation}\label{eq:distanceplane}
 -(B_P,\lambda)=2\sqrt{Q(\lambda)}\sinh\sigma_\lambda(P).
\end{equation}
This follows by decomposing $B_P$ along the unit normal.
Independent vectors spanning a positive definite subspace of
rank $r=1,2,3$ cut out a plane, a geodesic and a point,
respectively. We keep the integral equations of the cycles.
In particular multiplying a vector by an integer changes
the integral equation even though it preserves the real locus.

The integral local system on $Y$ used for these intersections
has fibre $M_1'$, with dual $M_1$. The real tautological line
over a negative line has metric $\|X\|=\sqrt{-Q(X)}$.
At a rational point its integral fibre is
$\QQ X\cap M_1'$. We take $X$ primitive in $M_1'$ and positive
definite unless a multiple or the opposite sign is specified.
The dual tautological line has degree $\tfrac12\log m$ at
$P_X$, with $m=-Q(X)$. More generally, in degree $k$ multiply
the dual tensor power metric by $e^{-f(P)}$, with $f$ real, smooth
and invariant. The arithmetic degree on a finite rational
zero-cycle is given by linear extension of
\begin{equation}\label{eq:arithdegree}
 h_{k,f}(P_X)=\tfrac k2\log m+f(P_X).
\end{equation}
In particular $h_{0,\mathcal H}$ is the degree of the trivial
line with norm $e^{-\mathcal H}$.

For a rational homogeneous polynomial $s$ of degree $k$ in
the integral coordinates of $M_1'$, with $s(X)\ne0$, this
degree is
\begin{equation}\label{eq:sectdegree}
 \sum_\ell\ord_\ell s(X)\log\ell
        -\log\frac{|s(X)|}{m^{k/2}}+f(P_X).
\end{equation}
At a prime at which $s$ is integral, the first multiplicity
is the length of the cokernel of multiplication by $s(X)$
over $\ZZ_\ell$. The product formula proves independence of the
rational section, including invariance under the action of
$\Gamma$ on the integral data. Products of sections add the
degrees. Equivalently an equation may be changed by a
degree zero rational function $g$ if its real logarithm
changes by $-\log|g|$. At a common zero we restrict the
metrised line and use a rational section nonzero there. Such
a section exists even integrally for the first tensor power,
since $(X,M_1)=\ZZ$. This gives the same degree and defines
the restriction at a common component.

For $s(X)=(X,\lambda)$ with $Q(\lambda)>0$ and $f=0$ the
term at infinity is
\[
 -\log\big(2\sqrt{Q(\lambda)}\,|\sinh\sigma_\lambda(P_X)|\big)
\]
off $D_\lambda$. At a point on the plane the norm of the
normal derivative of the section is $2\sqrt{Q(\lambda)}$.
For the isotropic equation $\lambda=Y_L$ the term at infinity
in \eqref{eq:sectdegree} is $-2h_{P_X}(L)$,
so \eqref{eq:sectdegree} is \eqref{eq:contact}. If a negative
vector is marked with multiplicity $a$, that is, we use
$\ZZ aX$ in place of the saturated line, the finite
multiplicity for a linear equation increases by $\ord_\ell a$
and the degree increases by $\log|a|$. This convention is used
for the vectors of \eqref{eq:cycle}.

For a tuple $\boldsymbol\lambda=(\lambda_1,\ldots,\lambda_r)$
of independent integral equations write
\[
 A_{\boldsymbol\lambda}:M_1'\longrightarrow\ZZ^r,\quad
       V\longmapsto ((V,\lambda_i))_{i=1}^r,\qquad
 \operatorname{ind}(\boldsymbol\lambda)=[\ZZ^r:A_{\boldsymbol\lambda}M_1'] .
\]
The order of $\operatorname{ind}(\boldsymbol\lambda)$ at $\ell$ measures the
failure of the equations to be saturated over $\ZZ_\ell$.
The following product formula treats this index before the
last linear equation is restricted to a point.

\begin{proposition}\label{prop:four}
Suppose $\lambda_1,\lambda_2,\lambda_3$ span a positive
definite space, and let $X$ be the positive primitive generator
of their common kernel. With $G=((\lambda_i,\lambda_j))_{i,j\le3}$
we have
\begin{equation}\label{eq:triple}
 \det G=2d_F m\, \operatorname{ind}(\lambda_1,\lambda_2,\lambda_3)^2 .
\end{equation}
If $\lambda_4$ is independent of the first three, then
\begin{equation}\label{eq:four}
 \operatorname{ind}(\lambda_1,\ldots,\lambda_4)
   =\operatorname{ind}(\lambda_1,\lambda_2,\lambda_3)\,|(X,\lambda_4)|
   =\sqrt{|\det((\lambda_i,\lambda_j))_{i,j\le4}|/d_F}.
\end{equation}
The sum of the finite lengths in the successive intersections
is independent of the order of the equations.
\end{proposition}

\begin{proof}
For $r$ independent equations, projection onto the first
$r-1$ coordinates gives an exact sequence
\[
 0\longrightarrow
 \frac{\ZZ}{(\ker A_{(\lambda_1,\ldots,\lambda_{r-1})},\lambda_r)}
 \longrightarrow \operatorname{coker} A_{(\lambda_1,\ldots,\lambda_r)}
 \longrightarrow \operatorname{coker} A_{(\lambda_1,\ldots,\lambda_{r-1})}
 \longrightarrow0 .
\]
The first map is induced by the last coordinate. Taking local
lengths proves the assertion on order and gives the first
equality of \eqref{eq:four}. If $B$ is the Gram matrix on
$M_1'$ in a basis starting with $X$, then $\det B=-1/d_F$.
For three equations $A_{\boldsymbol\lambda}=(0\ \ A_0)$
and $|\det A_0|=\operatorname{ind}(\boldsymbol\lambda)$. In
$G=A_{\boldsymbol\lambda}B^{-1}A_{\boldsymbol\lambda}^{\rm t}$
the complementary minor of $B^{-1}$ has determinant
$(X,X)/\det B=2d_Fm$. This proves \eqref{eq:triple}.
Taking determinants for four equations proves \eqref{eq:four}.
\end{proof}

The finite index in \eqref{eq:four} is an intersection
multiplicity even when the four equations have a
positive dimensional common locus in the special fibre.
We use the projective space of lines of the integral lattice
at a prime. This calculation is equivariant for its change
of basis.

\begin{proposition}\label{prop:koszul}
Let $A$ be a square matrix of size $r$ over $\ZZ_\ell$ with
nonzero determinant. Let $\mathcal K^\bullet$ be the Koszul
complex of the $r$ linear equations given by its rows on
$\mathbf P^{r-1}_{\ZZ_\ell}$, with the structure sheaf in
degree zero. For every integer $j$ its intersection number is
\begin{equation}\label{eq:koszul}
 \sum_i(-1)^i\length_{\ZZ_\ell}
       \mathbb H^i(\mathbf P^{r-1}_{\ZZ_\ell},\mathcal K^\bullet(j))
            =\ord_\ell\det A .
\end{equation}
In particular, the local index of four equations is the
Euler characteristic of their derived intersection on
$\mathbf P(M_1'\otimes\ZZ_\ell)$.
\end{proposition}

\begin{proof}
The Koszul complex \cite[Tag~0621]{Stacks} is exact on the
generic fibre, so its
hypercohomology has finite length. For $j=1$, the terms
in degrees $-i$ with $2\le i\le r$ are sums of
$\mathcal O(1-i)$ and have zero cohomology
\cite[Tag~01XS]{Stacks}. Taking global sections of the
remaining two terms gives
$\ZZ_\ell^r\xrightarrow{A^{\rm t}}\ZZ_\ell^r$ in degrees
$-1,0$. The cokernel has the asserted length.

For independence of $j$, change bases to put $A$ in Smith
normal form. Row operations give isomorphic Koszul complexes,
and column operations are changes of coordinates. For $r=1$
the formula is immediate. For $r>1$ the difference between
the Euler characteristics for $j$ and $j-1$ is the Euler
characteristic on the last coordinate hyperplane, by the
restriction sequence applied term by term. There the last
equation vanishes identically. The restricted complex is the
direct sum of the Koszul complex of the first $r-1$ equations
twisted by $j$ and the same complex twisted by $j-1$ and
shifted by one. Their contributions cancel by induction.
\end{proof}

For fewer than four independent equations, their kernel in
$M_1'$ is saturated. Complete the equations locally by forms
restricting to a basis of the dual of the kernel. The square
matrix has determinant of order $\ord_\ell \operatorname{ind}(\boldsymbol\lambda)$,
as is seen in a basis beginning with the kernel. Thus
\eqref{eq:koszul} also computes the index of a partial
intersection independently of the complementary forms.

For cycles with varying markings we sum over simultaneous
$\Gamma$-orbits, with weight the reciprocal of the stabiliser
order whenever the stabiliser is finite. This convention is
compatible with passage to a subgroup $\Gamma_0$ of finite
index. For a marking with stabiliser $G$ the sum of weights
above it is $[\Gamma:\Gamma_0]/|G|$, by the orbit formula
for the right action of $G$ on $\Gamma_0\backslash\Gamma$.
One may thus compute a degree on a finite cover and divide
by its degree.

\subsection{The determinant pairing and geodesics}

Put $V=M_1\otimes\QQ$. For a rational subspace $U\subset V$
containing a negative vector, the negative lines in $U$ form
a totally geodesic subspace of dimension $\dim U-1$.
Use the lattice $U_{\ZZ}$ of the introduction and define
its determinant height
by
\begin{equation}\label{eq:detheight}
 h(U)=\tfrac12\log\left|\det\big((u_i,u_j)/2\big)\right|,
 \qquad (u_i)\ \text{a basis of } U_{\ZZ}.
\end{equation}
This also defines $h$ for any nondegenerate subspace, with
$h(0)=0$. The absolute determinant equals the determinant
of the majorant restricted to $U$ at any negative line in
$U$, since passing to the majorant reverses one sign. For
a point this gives $h(\QQ X)=h_{1,0}(P_X)$.

Let $U,W$ be nondegenerate subspaces such that
$K=U\cap W$ and $R=U+W$ are nondegenerate. The finite
intersection at $\ell$ and its real term are
\begin{equation}\label{eq:localpair}
 i_\ell(U,W)=
  \length_{\ZZ_\ell}\left(\frac{R_{\ZZ}}{U_{\ZZ}+W_{\ZZ}}\right)_\ell,
 \qquad i_\infty(U,W)=-\log J(U,W).
\end{equation}
Here $J(U,W)$ is the absolute determinant of addition from
$(U\cap K^\perp)\oplus(W\cap K^\perp)$ to $R\cap K^\perp$,
using the volume forms of the absolute Gram determinants
for $(\,\cdot\,,\,\cdot\,)/2$. In particular if the two
spaces meet in a negative line this is an ordinary Euclidean
volume in the tangent space there.

\begin{theorem}\label{thm:detpair}
The pairing of the two marked cycles satisfies
\begin{equation}\label{eq:detpair}
 \sum_\ell i_\ell(U,W)\log\ell+i_\infty(U,W)
       =h(U)+h(W)-h(K)-h(R).
\end{equation}
For a direct sum of several subspaces with nondegenerate
partial sums, the successive local contributions at each
place are independent of the bracketing and order. The same
statement on the dual lattice applies to the equations cutting
out an intersection. When $U,W$ are complementary the total
is $h(U)+h(W)-h(V)$ and is therefore unchanged under independent
$\Gamma$-translations which keep the subspaces complementary.
\end{theorem}

\begin{proof}
Choose a basis of $K_{\ZZ}$ and extend it separately to
bases of $U_{\ZZ}$ and $W_{\ZZ}$. This is possible since
$K_{\ZZ}$ is saturated in both. The combined list with
the common basis taken once spans $U_{\ZZ}+W_{\ZZ}$. Its
logarithmic volume equals
$h(R)+\sum_\ell i_\ell(U,W)\log\ell$. Projecting the two
complementary lists orthogonally off $K$ leaves the combined
volume unchanged. Its logarithm is therefore
$h(U)+h(W)-h(K)+\log J(U,W)$, as claimed.
In a direct sum, successive local lengths add to the length
of the saturation quotient of the sum of the original
lattices. Successive real determinants multiply to the
absolute determinant of addition from the full direct sum.
Both assertions are independent of the chosen order.
The same argument uses $M_1$ in place of $M_1'$ for the dual
lattice.
\end{proof}

For complementary subspaces the same local terms result
from the annihilators on the dual lattice. Indeed the index
of $U_{\ZZ}+W_{\ZZ}$ equals the absolute determinant of
$W_{\ZZ}\to M_1'/U_{\ZZ}$. Transposing gives the determinant of
$M_1\cap U^\perp\to W_{\ZZ}^{\vee}$, which computes the
index of the two annihilators. At infinity the two identities
\eqref{eq:detpair} agree, since projection onto $U^\perp$
identifies $M_1'/U_{\ZZ}$ with the lattice dual to
$M_1\cap U^\perp$ for $(\,\cdot\,,\,\cdot\,)$. In detail,
writing $h^\vee$ for \eqref{eq:detheight} computed in $M_1$,
\[
 h(U)-h(V)=h^\vee(U^\perp)+\dim(U^\perp)\log2 .
\]
The same identity holds for $W$, and
$h(V)+h^\vee(V)=-4\log2$. This proves equality at infinity.

For $U=\QQ X$ and $W=\lambda^\perp$ with $\lambda$ primitive
in $M_1$ and $(X,\lambda)\ne0$, the quotient in
\eqref{eq:localpair} is $\ZZ/(X,\lambda)\ZZ$, since
$(M_1',\lambda)=\ZZ$. Projection onto $\QQ\lambda$ gives
$J=|\sinh\sigma_\lambda(P_X)|$ and
$h(W)-h(V)=\log(2\sqrt{Q(\lambda)})$. Removing this last
normalisation gives exactly \eqref{eq:sectdegree}. On the
dual lattice four independent plane equations with the
given markings have total pairing
\begin{equation}\label{eq:fourmetric}
 \log \operatorname{ind}(\boldsymbol\lambda)-
  \tfrac12\log
       \frac{|\det((\lambda_i,\lambda_j))|}
            {\prod_i 2Q(\lambda_i)}
   =\tfrac12\sum_i\log(2Q(\lambda_i))-\tfrac12\log d_F .
\end{equation}
Here an imprimitive equation contributes the index of its
marking. Formula \eqref{eq:fourmetric} also follows from
\eqref{eq:four}. For fixed nonsingular Gram matrix there are
only finitely many simultaneous orbits of these quadruples.
Indeed the matrix with columns $\lambda_i$ has fixed absolute
determinant and hence finitely many possibilities for its row
lattice. Matrices with the same row lattice differ by a left
integral isometry. The image of $\Gamma$ has finite index
in the effective integral orthogonal group, since it is a
lattice in the hyperbolic isometry group and the latter
integral group is discrete.

\begin{corollary}\label{cor:skew}
Let $U,W$ have signature $(1,1)$ and define two skew
geodesics. Write $a$ for the length of their common
perpendicular and $\theta$ for the angle of their tangents
after parallel transport along it. Then
\begin{equation}\label{eq:skew}
 \log[M_1':U_{\ZZ}+W_{\ZZ}]
      -\log(\sinh a\,|\sin\theta|)
      =h(U)+h(W)-h(V).
\end{equation}
For distinct geodesics meeting in $\HH_3$ the real term
in \eqref{eq:detpair} is $-\log|\sin\theta|$.
\end{corollary}

\begin{proof}
In a Lorentz orthonormal basis with $e_0$ negative, take
$e_0,e_1$ for the first geodesic and
\[
 \cosh a\,e_0+\sinh a\,e_2,\qquad
 \cos\theta\,e_1+\sin\theta\,e_3
\]
for the second. Their absolute determinant is
$\sinh a\,|\sin\theta|$. For intersecting geodesics project
off the common real line $\RR e_0$ first. The remaining two
unit tangents have area $|\sin\theta|$.
\end{proof}

In \eqref{eq:skew} the two terms on the left may change
under independent translations, but their sum for skew lifts
depends only on the two geodesics on $Y$.
The determinant formula requires nondegenerate subspaces.
For asymptotic ends the common line is isotropic. The
integral data at such an end are given instead by
\eqref{eq:light} and \eqref{eq:contact}.

\subsection{The product of cycles on the quotient}\label{sec:product}

To form intersections on $Y$, take a $\Gamma$-invariant
locally finite sum with rational coefficients of the subspaces
of $\HH_3$ defined by rational $U$ containing a negative vector.
Its codimension is $4-\dim U$ for a homogeneous sum.
At each branch we retain the local contributions already
incurred. We write $[U,\alpha]$ for such a branch,
where $\alpha=(\alpha_\ell,\alpha_\infty)$ has integral
entries at the finite primes, almost all zero, and a real
entry at infinity. A saturated subspace starts with $\alpha=0$.
An equation $\lambda=b\lambda_0$ with $\lambda_0$ primitive
starts with $\alpha_\ell=\ord_\ell b$. We specify the metric
at infinity below. Local finiteness means that only finitely
many summands meet a given compact subset of $\HH_3$.

We take the transverse part of intersection, counting branches
without orientation signs. For $K=U\cap W$ containing a
negative vector and $U+W=V$ put
\begin{equation}\label{eq:product}
 [U,\alpha]\cdot[W,\beta]=
     [K,\alpha+\beta+i(U,W)],
 \qquad i(U,W)=\big(i_\ell(U,W),i_\infty(U,W)\big)
\end{equation}
using \eqref{eq:localpair}. In all other cases the transverse
part is zero. Extend by bilinearity. This convention omits,
for instance, a plane containing the whole geodesic being
intersected. Restriction of a metrised line along a common
component is the separate operation in \eqref{eq:sectdegree}.

For a zero-cycle with finitely many orbits we take the degree
by summing
\begin{equation}\label{eq:topdegree}
  h_{k,f}(P_X)+\sum_\ell\alpha_\ell\log\ell+\alpha_\infty,
       \qquad K=\QQ X ,
\end{equation}
with the given coefficients and orbifold weights. Here $X$ is
positive and primitive. When several branches have the same
point and local contributions we add their coefficients
before dividing by $|\Gamma_X|$. Equivalently we sum over
simultaneous orbits of branches with their own stabilisers.

\begin{theorem}\label{thm:product}
The product \eqref{eq:product} is commutative and associative
on the graded space of these cycles. It satisfies the projection
formula for a finite covering $\pi:\Gamma_0\backslash\HH_3\to Y$,
\[
 \pi_*(A\cdot\pi^*B)=(\pi_*A)\cdot B.
\]
With the pulled back metric the degree of a zero-cycle
equals that of its pushforward.

For three plane equations $\lambda_i$ meeting transversely
at $P_X$, set $n_i=Q(\lambda_i)$ and
$G=((\lambda_i,\lambda_j))$. With the finite markings above
and initial real entries zero the product has entries
\begin{equation}\label{eq:tripleplaces}
 \alpha_\ell=\ord_\ell\operatorname{ind}(\boldsymbol\lambda),
 \qquad \alpha_\infty=-\frac12\log\frac{\det G}{8n_1n_2n_3}.
\end{equation}
Its contribution to \eqref{eq:topdegree} for $k=1$ is
$\tfrac12\log(4n_1n_2n_3/d_F)+f(P_X)$ before the orbifold
weight.
\end{theorem}

\begin{proof}
Local finiteness is preserved since each of the two factors
must meet the compact set in question. A multiple intersection
can contribute in any order precisely when its common kernel
contains a negative vector and the normal spaces form a direct
sum. These conditions then hold for every subcollection.

For two such branches work in the quotient lattice
$M_1'/K_{\ZZ}$, whose dual is $M_1\cap K^\perp$.
The images of $U_{\ZZ}$ and $W_{\ZZ}$ are saturated there
and complementary over $\QQ$. The transpose argument following
Theorem~\ref{thm:detpair} identifies $i_\ell(U,W)$ with the
length of
\[
 \frac{M_1\cap K^\perp}
 {(M_1\cap U^\perp)+(M_1\cap W^\perp)}
\]
at $\ell$. In the Euclidean space $K^\perp$ the determinant
of addition for the tangent complements equals that for the
two normal spaces. Indeed, extend orthonormal bases of the two
tangent complements by bases of their respective normals.
The two absolute determinants are complementary minors of the
orthogonal change of basis matrix. Thus all the entries in
\eqref{eq:product} are computed by direct sums of normal spaces.
The local additivity in Theorem~\ref{thm:detpair} proves
associativity at every place. Symmetry is immediate.

The operations commute with the action of $\Gamma$.
Pullback retains the same family on the universal cover and
pushforward sums its translates over $\Gamma/\Gamma_0$.
Since $B$ is invariant, the projection formula follows
term by term. A point above $P_X$ with stabiliser
$(\Gamma_0)_X$ occurs in its pushforward with multiplicity
$|\Gamma_X|/|(\Gamma_0)_X|$. Dividing by $|\Gamma_X|$ proves
the degree assertion.

For three planes the integral lattice of normals is generated
by the $\lambda_i$ before saturation. Its index in
$M_1\cap X^\perp$ is the greatest common divisor of the maximal
minors of $A_{\boldsymbol\lambda}$. This is exactly
$\operatorname{ind}(\boldsymbol\lambda)$. At infinity the
normal vectors of length one have squared volume
$\det G/(8n_1n_2n_3)$. This proves \eqref{eq:tripleplaces}.
Substitute \eqref{eq:triple} into \eqref{eq:topdegree}.
\end{proof}

There are two useful choices of metric. With unit normals the
real entry of each original plane is zero and the product
records the angles. With the metric on the linear equations
of \eqref{eq:sectdegree} one subtracts $\log(2\sqrt{n_i})$
for each plane, the logarithm of its normal derivative.
For the latter metric the contribution of the triple becomes
\begin{equation}\label{eq:metrisedtriple}
 h(V)+f(P_X)=-\tfrac12\log d_F-2\log2+f(P_X).
\end{equation}
This degree is unchanged on rescaling any of the integral
equations. For fixed positive $n_i$ there are finitely many
orbits of transverse triples. Indeed \eqref{eq:triple} and
$\det G\le8n_1n_2n_3$ bound $m$, with $d_Fm$ integral.
The point cycles are finite as shown below, and at a given
point the integral normals of fixed norm form a finite set.

The product is defined on cycles with their lattice data.
We impose no rational equivalence on arbitrary cycles of
$Y$. In particular the lengths are taken on the integral
lattices over a branch, without assuming an arithmetic
model of the threefold.

\subsection{Generating series for incident planes}

For primitive $X\in M_1'$ with $Q(X)=-m$ let
$K_X=M_1\cap X^\perp$, a positive definite ternary lattice.
It is the lattice of integral equations of planes through
$P_X$. If $(X,\lambda)=b$, then
\[
 \eta=\lambda+\frac{b}{2m}X\in K_X',\qquad
 Q(\eta)=Q(\lambda)+\frac{b^2}{4m}.
\]
As $\lambda$ varies in $M_1$ with this pairing, $\eta$
runs once through a coset of $K_X$. Indeed the pairing
surjects onto $\ZZ$ and has kernel $K_X$. In particular
for $b\ne0$ the series of local lengths
\[
 \sum_{\substack{\lambda\in M_1\\(X,\lambda)=b}}
       \ord_\ell b\,q^{Q(\lambda)+b^2/(4m)}
\]
is $\ord_\ell b$ times one component of the theta series
of $K_X$. Restricting to real planes removes precisely the
terms of exponent at most $b^2/(4m)$. For $b=0$ the degree
of the restriction is given by \eqref{eq:arithdegree}.

Let $Z^0_+(m,\mu)$ denote the part of \eqref{eq:cycle}
with $X$ primitive and positive definite, retaining the vector
as a marking. These sets of orbits are finite. In a compact
part of a fundamental domain this follows from the majorant
in \eqref{eq:major}. In any cusp the transformed vector has
nonzero integral lower right entry, so its height is at most
$\sqrt m$, by \eqref{eq:onegenus}. The same proof applies
to \eqref{eq:cycle}.

\begin{theorem}\label{thm:frame}
For $T$ positive definite of size three consider ordered triples
of integral plane equations with $((\lambda_i,\lambda_j)/2)=T$
whose common kernel has positive primitive generator $X$ in
$Z^0_+(m,\mu)$. We retain the signs of the equations.
The degree of the underlying point cycle with metric
\eqref{eq:arithdegree} is
\begin{equation}\label{eq:frametrace}
 \sum_{[\boldsymbol\lambda]}
 \frac{h_{k,f}(P_X)}{|\Gamma_{\boldsymbol\lambda}|}
   =\sum_{[X]\in Z^0_+(m,\mu)}
     \frac{h_{k,f}(P_X)}{|\Gamma_X|}
     \#\{\boldsymbol\lambda\in K_X^3:
                   ((\lambda_i,\lambda_j)/2)=T\}.
\end{equation}
Including the dependent triples on the right gives the
coefficients of a Siegel modular form of degree three and
weight $3/2$ on a common finite index subgroup of the
metaplectic group. The constant coefficient is
$Z^0_+(m,\mu)(h_{k,f})$.

The same modularity holds for the degree of the product
\eqref{eq:product} with $k=1$ and the metric of the linear
equations. In this case replace $h_{k,f}(P_X)$ throughout
by $h(V)+f(P_X)$.
\end{theorem}

\begin{proof}
For fixed $X$ the triples on the right form a finite set by
positive definiteness. An element fixing a triple preserves
the positive ray in its kernel and hence fixes $X$. The
orbit formula for $\Gamma_X$ gives \eqref{eq:frametrace}.
For a complex symmetric matrix $W$ of size three with
positive definite imaginary part the generating series is
\[
 \sum_{[X]\in Z^0_+(m,\mu)}
 \frac{h_{k,f}(P_X)}{|\Gamma_X|}
 \sum_{\boldsymbol\lambda\in K_X^3}
 e\left(\tfrac12\tr\big(((\lambda_i,\lambda_j))W\big)\right).
\]
The inner sum is the zero component of the degree three theta
series of $K_X$. To see its transformation law include all
cosets of $(K_X'/K_X)^3$. Translation by an integral symmetric
matrix acts by the corresponding quadratic phases and a
unimodular change of basis permutes the cosets, up to the
metaplectic factor. Poisson summation for $W\mapsto-W^{-1}$
gives the factor $\det(W/\ii)^{3/2}$ and the unitary finite
Fourier transform on these cosets. These are the generators
of the theta transformation law. For completeness, these matrices normalise
the finite group generated by translations of the cosets,
multiplication by their characters and the roots of unity in
the displayed transformation laws. The common commutant of
translations and characters consists of scalars. Thus the
projective image is finite. The determinants of the generator
matrices are roots of unity of bounded order, since inversion
is a normalised Fourier transform up to a root of unity. This
gives finite image also before passing to projective matrices.
We may intersect the kernels for the finitely many $X$. Every transformed component has positive
semidefinite indices. The constant coefficient counts only
the zero triple.

For the product, \eqref{eq:metrisedtriple} includes both the
local lengths and the real determinant in the degree. The
resulting weight is independent of the equations through
$P_X$. Thus the same theta series with these new weights
gives the assertion. The singular indices in its completion
count dependent triples through a marked point. They do not
represent transverse intersections.
\end{proof}

We can retain the finite lengths separately. For a prime
$\ell$ and $a\ge1$, choose a basis of $K_X$ and write $B$
for the matrix with columns $\lambda_1,\lambda_2,\lambda_3$
in this basis. Impose
\begin{equation}\label{eq:triplecong}
             \det B\equiv0\pmod{\ell^a}.
\end{equation}
This condition is independent of the basis. It cuts out a
finite union of cosets of $(\ell^a K_X)^3$ in $K_X^3$.
Each gives a theta component for $\ell^a K_X$. Thus at
each $a$ the restricted series, with any fixed weights on
the finitely many $[X]$, is again modular of weight $3/2$
on a finite index subgroup. For $T>0$ the absolute value
of $\det B$ is $\operatorname{ind}(\boldsymbol\lambda)$,
by the proof of Theorem~\ref{thm:product}. Summing these
coefficients over $a\ge1$ with weight one on each $[X]$
and the usual stabiliser denominators gives the total
length at $\ell$. By \eqref{eq:triple} this sum is finite
at each positive definite index. The level of the individual
theta series may increase with $a$.

For $k=0$ and $f=\mathcal H$ the constant coefficient of the
unrestricted series is itself a Bianchi height. Equivalently take the difference
of the product degrees for $f=\mathcal H$ and $f=0$ at $k=1$.
To recover the full trace add both signs and the imprimitive
terms. More precisely,
\begin{equation}\label{eq:mult}
 Z(m,\mu)=\sum_{\substack{a\ge1,\ \alpha\in D_{M_1}\\a\alpha=\mu}}
     \big(Z^0_+(m/a^2,\alpha)+Z^0_+(m/a^2,-\alpha)\big).
\end{equation}
An inadmissible norm gives the empty cycle, so only $a^2\mid N$
can occur. Each stabiliser is unchanged on scaling. Thus the
constant coefficients in Theorem~\ref{thm:frame}, summed as
in \eqref{eq:mult}, give the traces in Theorem~\ref{thm:degree}.

\section{The theta lift as a sum of arithmetic intersections}\label{sec:lift}

\subsection{The height zeta function}

We first continue $U(P,s)$ and compute its constant terms.
For a fractional ideal $I$ put $K_I=I\bar I^{-1}$ and let
$M_I$ be obtained from $M_1$ by replacing $\OO$ in the upper
off-diagonal entry by $K_I$. At a cusp we use
$g\in\mathrm{GL}_2(F)$ satisfying
\begin{equation}\label{eq:onegenus}
 g\OO^2=I\oplus\bar I,\qquad
 |\det g|=N(I),\qquad g\cdot M_1=M_I.
\end{equation}
The first equality follows from the Steinitz theorem, since
$I\bar I$ is principal, and the second by covolumes. To see the
third, the matrices $ww^*$ with $w\in\OO^2$ span $M_1$ over
$\ZZ$. For $w\in I\oplus\bar I$ their diagonal entries generate
$N(I)\ZZ$ separately by local generation of the ideals.
The off-diagonal entries generate $I^2$. Dividing by $N(I)$
gives $M_I$. If $(c,d)$ is the bottom row of $g$, then
$g^{-1}\infty=[d:-c]$ has coordinate ideal $\bar I$. These
cusps represent the ideal classes once. The translations
at infinity in the new coordinates form $K_I$ and the
rotation group has order $w_D/2$.

For $\Re s>2$ we have
\begin{equation}\label{eq:epstein}
 w_D\zeta_F(s)U(P,s)=
 \sum_{[J]\in\operatorname{Cl}(F)}
       N(J)^s\sum_{0\ne w\in J\oplus J}\|w\|_P^{-2s}.
\end{equation}
Indeed on $L=Fw_0$ with coordinate ideal $\mathfrak a$ write
$w=\alpha w_0$. The ideal $(\alpha)\mathfrak a J^{-1}$
is integral exactly when $w\in J\oplus J$. As $[J]$ varies
each integral ideal occurs $w_D$ times. This proves
\eqref{eq:epstein} and absolute convergence. The right side
is a sum of Epstein zeta functions of real rank four. For
completeness, the Mellin integral for each sum uses the
Gaussian $e^{-\pi y\|w\|_P^2}$ with its zero term removed.
At $y=0$ Poisson summation gives a constant times $y^{-2}$
minus one, up to an exponentially small error. After division
by $\pi^{-s}\Gamma(s)$ the only pole is at $s=2$. The argument
is locally uniform with all derivatives in $P$. Since
$\zeta_F(s)$ has a simple pole at one, $U(P,1)=0$.
This is the rank two height zeta function in the terminology
of \cite{Maruyama}.

In the coordinates $gP=(z,t)$ the summands on the right of
\eqref{eq:epstein} have $w\in IJ\oplus\bar I J$ with factor
$N(IJ)^s$, by \eqref{eq:herm}. Denote by $U_0(t,s)$ the
constant term using Haar measure of mass one on $\CC/K_I$.
Then
\begin{equation}\label{eq:epsteinzero}
 \zeta_F(s)U_0(t,s)=
       \zeta_F(s)t^s+
       \frac{2\pi}{\sqrt{d_F}}\frac{\zeta_F(s-1)}{s-1}t^{2-s}.
\end{equation}
The first term is the contribution of $b=0$. For
$0\ne b\in\bar I J$ we have $bK_I\subset IJ$, so the mean
of the sum over $a\in IJ$ is
\[
 \frac{1}{\vol(\CC/IJ)}
     \int_{\CC}\frac{t^s\,\dd x\dd y}
              {(|z|^2+|b|^2t^2)^s}
   =\frac{2\pi t^{2-s}|b|^{2-2s}}
           {\sqrt{d_F}N(IJ)(s-1)} .
\]
Summing over $b$ and the classes gives the second term.

Write $L(s,\chi_D)$ for the Dirichlet $L$-function without
its archimedean factor. Expanding \eqref{eq:epsteinzero}
at $s=1$, the pole terms cancel since
$2\pi\zeta_F(0)/\sqrt{d_F}=-L(1,\chi_D)$. Thus
\begin{align*}
 \frac{U_0'(t,1)}t
   &=2\log t+\gamma_{\rm E}+
     \frac{L'}L(1,\chi_D)-\log(2\pi)-\frac{L'}L(0,\chi_D)\\
   &=2\log t+\log d_F-2\log(2\pi)+2\frac{L'}L(1,\chi_D).
\end{align*}
Here we used the functional equation of
$(d_F/\pi)^{(s+1)/2}\Gamma((s+1)/2)L(s,\chi_D)$. By the
Chowla--Selberg formula in the convention of
\cite[(10.82)]{KRYH},
\[
 4h_{\rm Fal}^*(E)=\log d_F+2\frac{L'}L(1,\chi_D)
                              -\log\pi-\gamma_{\rm E}.
\]
This identifies $U_0'(t,1)/4$ with the right side of
\eqref{eq:heightconstant}. The height in this identity is
that of the CM elliptic curve. It is constant as the metric
$P$ on $\OO^2$ varies.

\subsection{Unfolding the coherent Eisenstein series}

The discriminant module of $M_1$ is that of $K_1$, since
the diagonal entries give a unimodular hyperbolic plane. It
is anisotropic. Indeed an element of $\mathfrak d^{-1}$ of
integral norm is integral at the ramified primes, where the
residue degree is one, and is already integral elsewhere.
The action of $\Gamma$ on this module is trivial. To see
this multiply the upper off-diagonal entry by $\sqrt D$ and
reduce modulo $\mathfrak d$. The action is multiplication
by the determinant, since conjugation is trivial modulo
$\mathfrak d$.

Put $\rho=\rho_{M_1}=\rho_{K_1}$. On the standard basis it is
given by
\[
 \rho(T)\ve_\mu=e(Q(\mu))\ve_\mu,\qquad
 \rho(S)\ve_\mu=-\frac{\ii}{\sqrt{d_F}}
           \sum_{\nu\in D_{M_1}}e(-(\mu,\nu))\ve_\nu,
\]
where $T=\mat1101$ and $S=\mat0{-1}10$.
For $\gamma=\mat abcd\in\SL(\ZZ)$ we write
$f|_{1,\rho}\gamma=(c\tau+d)^{-1}\rho(\gamma)^{-1}f(\gamma\tau)$.
We use the pairing
$\pair fg=\sum_\mu f_\mu\overline{g_\mu}$. We
use the normalisations of \cite[(2.6)--(2.7)]{BG},
\begin{equation}\label{eq:lift}
\begin{split}
 \Theta_{M_1,1}(\tau,P)
  &=\sqrt v\sum_{X\in M_1'}q^{Q(X)}
              e^{-2\pi v x_4(X,P)^2}\ve_{X+M_1},\\
 \Phi_{M_1,1}(f)(P)
  &=\tfrac14\FP\int_{\cF}
       \pair{\Theta_{M_1,1}(\tau,P)}{f(\tau)}
                     \frac{\dd u\dd v}{v}.
\end{split}
\end{equation}
The theta function has weight one and type $\rho$ by Poisson
summation. For integrals on $\cF$ we use
\cite[Appendix~A]{BMMF}. In $\FP\int_{\cF}$ we first
integrate over a period at each height. We then take
$\FP_T$ of the integral up to height $T$. At an interior
pole we take the circular Cauchy principal value. For a
family we continue the cusp powers before taking the Laurent
constant. If an exponent vanishes, the correction is given
by \cite[Lemma~A.2]{BMMF}.

With $\Gamma_\infty=\langle T,-1\rangle$ let
\[
 E_{K_1}(\tau,r)=
 \sum_{\gamma\in\Gamma_\infty\backslash\SL(\ZZ)}
             (v^{r/2}\ve_0)|_{1,\rho}\gamma .
\]
The value at zero is $2E_{K_1}$. In fact the binary
Siegel--Weil formula \cite[Proposition~2.2]{BY} gives
\begin{equation}\label{eq:average}
 E_{K_1}(\tau)=\frac1{h_D}
       \sum_{[I]\in\operatorname{Cl}(F)}\Theta_{K_I}^{(0)}(\tau),
 \qquad \Theta_{K_I}^{(0)}(\tau)
   =\sum_{\nu\in K_I'}q^{|\nu|^2}\ve_{\nu+K_I}.
\end{equation}
Here $K_I'=\mathfrak d^{-1}K_I$. Locally we transport
the classes of $K_1$ by multiplication by $\alpha/\bar\alpha$
for a generator $\alpha$ of $I$. A change by a local unit
acts trivially modulo $\mathfrak d$. The map from the CM torus
to the special orthogonal group is $a\mapsto a/\bar a$.
Pulling the integral back by this map gives equal mass to all
ideal classes by Hilbert's Theorem~90. Conjugating the theta
function for the negative norm and dividing by $v$ gives
\eqref{eq:average} with constant term $\ve_0$.

\begin{proposition}\label{prop:unfold}
As meromorphic functions of $s$ one has
\begin{equation}\label{eq:unfold}
 \Phi_{M_1,1}\big(E_{K_1}(\cdot,\bar s-1)\big)(P)
 =\frac{\Gamma(s/2)}{2\pi^{s/2}}\zeta(s)U(P,s).
\end{equation}
\end{proposition}

\begin{proof}
For $\Re s>4$ we unfold at height $T$ as in
\cite[Appendix~A.4]{BMMF}. The translates fill the strip
below $T$ except for the images of the horoball $v>T$ at
finite cusps. These images lie below $1/T$. The absolute value of
the theta function is $O_P(v^{-3/2})$ for $0<v<1$ by the
rank four majorant. Multiplication by $v^{(\Re s-1)/2}/v$
gives an integrable bound at zero. Thus the removed lower
neighbourhoods contribute $o(1)$.

The $u$-integral in the strip retains exactly the vectors
$X\in M_1$ with $Q(X)=0$. The zero vector gives $2T^{s/2}/s$
before the factor $1/4$, and $\FP_T(2T^{s/2}/s)=0$. For
$X=\pm jY_L$ one has $x_4^2=j^2 H_P(L)^2/2$ by
\eqref{eq:coords} and \eqref{eq:light}. The two signs give
\[
 \frac12\sum_{L}\sum_{j\ge1}
   \int_0^\infty e^{-\pi v j^2H_P(L)^2} v^{s/2}\frac{\dd v}v
   =\frac{\Gamma(s/2)}{2\pi^{s/2}}\zeta(s)U(P,s).
\]
This proves the identity in the initial half-plane.

For continuation on $\cF$ only the two constant powers
of the Eisenstein series times the zero vector need be
subtracted at the cusp. With measure $\dd v/v$ the powers
are $v^{s/2}$ and $v^{1-s/2}$. The remainder decays
exponentially locally uniformly away from poles. Neither
power has exponent zero at $s=1$, so the continued integral
there equals the integral of the central value. The right
side continues by \eqref{eq:epstein}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:intrinsic}]
Since $U(P,1)=0$, evaluation of \eqref{eq:unfold} at one
gives $2\mathcal H(P)=U'(P,1)/2$. Smoothness follows from
\eqref{eq:epstein}. Each term of $U(P,s)$ is an isometric
translate of $t^s$ up to a constant, by \eqref{eq:light}.
Its eigenvalue for $\mathcal L_3$ is $s(s-2)$. Summing first
in the half-plane of convergence, continuing and differentiating
at one gives $(\mathcal L_3+1)\mathcal H=0$.
The computed constant term gives
\eqref{eq:heightconstant}. Finally for $\Re s>2$ the line
formula gives
\[
 \sum_L e^{-2s I_P(L,L')}=H_P(L')^{-s}U(P,s).
\]
Differentiating and continuing to $s=1$ proves the last
assertion of \eqref{eq:intheight}. The term $L=L'$ is
essential for this equality.
\end{proof}

\subsection{The Hecke action}

For a principal prime ideal $\mathfrak p=(\pi)$ let
$T_{\mathfrak p}$ be the unnormalised sum over sublattices
$\Lambda\subset\OO^2$ with quotient $\OO/\mathfrak p$.
Use a basis of determinant $\pi$ and divide the squared
metric on $\Lambda$ by $\sqrt{N\mathfrak p}$ to restore
determinant one. The point of $Y$ so obtained is independent
of the chosen basis of this determinant.

\begin{corollary}\label{cor:hecke}
With $q_{\mathfrak p}=N\mathfrak p$ we have
\[
 T_{\mathfrak p}U(P,s)=
     (q_{\mathfrak p}^{s/2}+q_{\mathfrak p}^{1-s/2})U(P,s),
 \qquad T_{\mathfrak p}\mathcal H=2\sqrt{q_{\mathfrak p}}\,\mathcal H .
\]
\end{corollary}

\begin{proof}
For each rational line $L$, one of the $q_{\mathfrak p}+1$
sublattices contains $L_{\OO}$ and the others meet it in
$\mathfrak p L_{\OO}$. This follows by reducing the saturated
line modulo $\mathfrak p$. The height $H_P(L)$ is multiplied
by $q_{\mathfrak p}^{-1/2}$ in the first case and by
$q_{\mathfrak p}^{1/2}$ in the others. Sum for $\Re s>2$
and use Theorem~\ref{thm:intrinsic} after differentiation.
\end{proof}

\section{Local intersections at the cusps}\label{sec:local}

\subsection{Counting the contact with an isotropic line}

For the end $\infty$, $Y_\infty=\mat1000$ and
$|(X,Y_\infty)|=|c|$ in \eqref{eq:cycle}. If $X$ is positive
definite and $c=b>0$, its first entry is $(|\nu|^2+m)/b$.
Thus the contact in \eqref{eq:contact} has the following
counting series, in the notation of \cite[Theorem~5.2]{BG},
\begin{equation}\label{eq:congruence}
 G_b(m,\mu,0)=
 \#\{\nu\in(\mu+\OO)/b\OO:|\nu|^2+m\in b\ZZ\},\qquad
 Z_{m,\mu}(0,s)=\sum_{b\ge1}\frac{G_b(m,\mu,0)}{b^s}.
\end{equation}
The last index $0$ denotes the constant Fourier coefficient at
the cusp. The condition on $\nu$ is independent of its
representative, since $\mu\in\mathfrak d^{-1}/\OO$.
We will retain the notation $Z(m,\mu)$ for the point cycle.

\begin{proposition}\label{prop:orbit}
For $\Re s>2$ one has
\begin{equation}\label{eq:orbit}
 Z(m,\mu)\big(U(\cdot,s)\big)=
             \frac{4h_D}{w_D}m^{s/2} Z_{m,\mu}(0,s).
\end{equation}
In particular
\begin{equation}\label{eq:localderivative}
 Z(m,\mu)(\mathcal H)=
       \frac{h_D\sqrt m}{w_D}Z_{m,\mu}'(0,1),\qquad
 A_\mu(m)=-4L(1,\chi_D)Z_{m,\mu}'(0,1).
\end{equation}
The prime means differentiation in $s$.
\end{proposition}

\begin{proof}
By \eqref{eq:contact} the left side of \eqref{eq:orbit} is
the sum of $m^{s/2}|(X,Y_L)|^{-s}$ over simultaneous orbits
of $(X,L)$, divided by their stabiliser orders. Indeed for
each $X$ the group $\Gamma_X$ is finite. Sum first over the
orbits of $L$. At $\infty$ the translations take $\nu$ to
$\nu+b\alpha$, $\alpha\in\OO$. They act freely. Dividing the
count by the rotation order $w_D/2$ therefore gives the
orbifold sum for positive $X$. For negative $X$ replace
$\mu$ by $-\mu$, which leaves the count unchanged.

At the other cusps the same argument uses $K_I$ in place
of $\OO$ and the transported class. To compare the counts,
work locally at each prime. The norm isometry given by a
local generator of $I$ as in \eqref{eq:average} transports
$K_1$ to $K_I$. The resulting action on the discriminant
module may differ from that of $g$ in \eqref{eq:onegenus}.
The local count depends only on $m$ for all classes with
$m+Q(\mu)\in\ZZ_\ell$, as shown in Lemma~\ref{lem:factors}
below. The Chinese remainder theorem gives the same $G_b$
at each of the $h_D$ cusps. This proves \eqref{eq:orbit}.
Since $U(P,1)=0$, differentiation gives the first identity
in \eqref{eq:localderivative}. The second follows by the
class number formula $L(1,\chi_D)=2\pi h_D/(w_D\sqrt{d_F})$.
\end{proof}

There is also a direct interpretation of the derivative.
The intersection of the marked line $\ZZ X$ with the linear
equation $Y_L$ has finite degree $\log b$. Thus
\begin{equation}\label{eq:reglocal}
 A_\mu(m)=4L(1,\chi_D)
   \left.\sum_{b\ge1}G_b(m,\mu,0)\frac{\log b}{b^s}\right|_{s=1}.
\end{equation}
For fixed $b$ all the multiplicities in this formula are
ordinary integral lengths. The full sum is a value by
continuation. We next compute its local contributions without
interchanging an infinite sum over primes with continuation.

\subsection{The local factors}

\begin{lemma}\label{lem:factors}
For a prime $\ell$ put $a=\ord_\ell N$ and $T=\ell^{1-s}$.
Then
\begin{equation}\label{eq:factor}
 \sum_{j\ge0} G_{\ell^j}(m,\mu,0)\ell^{-js}
     =\frac{1-\chi_D(\ell)\ell^{-s}}{1-\ell^{1-s}}F_\ell(T),
 \qquad
 F_\ell(T)=
 \begin{cases}
 \displaystyle\sum_{i=0}^a\chi_D(\ell)^iT^i&\ell\nmid d_F,\\
 1+(-m,D)_\ell T^a&\ell\mid d_F,\ a>0,\\
 1&\ell\mid d_F,\ a=0 .
 \end{cases}
\end{equation}
In the last case $(-m,D)_\ell=1$.
\end{lemma}

\begin{proof}
Write $\OO_\ell=\OO\otimes\ZZ_\ell$. At an unramified prime
the class vanishes and $a=\ord_\ell m$. At a split prime we
count $xy\equiv-m\bmod\ell^j$. If $1\le j\le a$, each order
$0,\ldots,j-1$ of $x$ gives $(1-\ell^{-1})\ell^j$ pairs,
and $x=0$ gives $\ell^j$ pairs. For $j>a$ the possible orders
are $0,\ldots,a$, each giving $(1-\ell^{-1})\ell^j$ pairs.
At an inert prime, for $j\le a$ the condition is divisibility
by $\ell^{\lceil j/2\rceil}$, giving $\ell^{2\lfloor j/2\rfloor}$
solutions. For $j>a$ there are no solutions for odd $a$.
For even $a$, division by $\ell^{a/2}$ and surjectivity of
the norm on unramified units give $(1+\ell^{-1})\ell^j$
solutions. Indeed the kernel on units modulo $\ell^{j-a}$
has order $(1+\ell^{-1})\ell^{j-a}$ and there are $\ell^a$
lifts. Summing the two counts gives the first case of
\eqref{eq:factor}.

Suppose $\ell\mid d_F$, and put $\delta=\ord_\ell d_F$.
The norm group is the kernel of $(\,\cdot\,,D)_\ell$ and
its character on $\ZZ_\ell^\times$ has conductor $\ell^\delta$.
The norm of a uniformiser has order one. We claim that
\begin{equation}\label{eq:ram}
 \ell^{-j}G_{\ell^j}(m,\mu,0)=
 \begin{cases}
 1 & a=0\ \text{or}\ j<a,\\
 1+(-m,D)_\ell& a>0,\ j\ge a .
 \end{cases}
\end{equation}
First let $\mu=0$ locally, so $a=\ord_\ell m+\delta$.
For $j\le\ord_\ell m$ we count elements of order at least
$j$ at the ramified prime. There are $\ell^j$ such classes
modulo $\ell^j\OO_\ell$. For $j>\ord_\ell m$ the order is
exactly $\ord_\ell m$. After removing this power of the
uniformiser, the norm on units is prescribed modulo
$\ell^{j-\ord_\ell m}$. On units the pushforward of Haar
probability is uniform on the norm subgroup. Modulo a power
below the conductor its image is the whole unit group, and
from the conductor onwards it has index two. More explicitly
the fraction of elements of the required order in $\OO_\ell$
is $(1-\ell^{-1})\ell^{-\ord_\ell m}$. Divide this by
$(1-\ell^{-1})\ell^{j-\ord_\ell m}$ and multiply by $\ell^{2j}$.
This gives $\ell^j$ before the character factor, as asserted.

For nonzero local class choose a lift $\alpha$ of $\mu$ and
put $r=-\ord_\ell N_{F/\QQ}(\alpha)$. Then
$1\le r\le\delta$, $\ord_\ell m=-r$ and $a=\delta-r$.
Writing $\mathfrak p$ for the ramified prime, the coset
$\alpha+\OO_\ell$ is
$\alpha(1+\mathfrak p^r\OO_\ell)$. We use
\begin{equation}\label{eq:units}
 N_{F/\QQ}(1+\mathfrak p^r\OO_\ell)
  =(1+\ell^r\ZZ_\ell)\cap
        N_{F/\QQ}(\OO_\ell^\times)\qquad(1\le r\le\delta).
\end{equation}
The inclusion follows from the norm expansion, since the
trace of $\mathfrak p^r$ lies in $\ell^r\ZZ_\ell$ for $r\le\delta$
by the different. For odd $\ell$ we have $r=1$ and all
principal units are squares of principal units. For $\ell=2$
and $r=1$ all units of $\OO_2$ are principal units. If
$r=2$ or $3$, squares of $1+4\ZZ_2$ give $1+8\ZZ_2$.
This suffices for $r=3$ and also for $r=2,\delta=3$ since
the character is then nontrivial on $1+4\ZZ_2$. For
$r=\delta=2$ write $F=\QQ(\sqrt u)$ with $u$ odd,
$u\equiv3\bmod4$. The norm of $1+2\sqrt u$ is $5\bmod8$.
This proves \eqref{eq:units} in the remaining case.

The target $-m/N_{F/\QQ}(\alpha)$ belongs to $1+\ell^r\ZZ_\ell$.
The congruence on the norm of the principal unit is modulo
$\ell^{j+r}$. Thus its probability is $\ell^{-j}$ if
$j+r<\delta$. If $r<\delta\le j+r$ this probability is
$\ell^{-j}(1+(-m,D)_\ell)$. For $r=\delta$ the character
is trivial on the target group and the probability is
$\ell^{-j}$ for every $j$. Here additive measure on the
coset corresponds to Haar probability on the principal
units, since multiplication by a unit preserves measure.
Multiplication by $\ell^{2j}$ proves \eqref{eq:ram}.
Summing \eqref{eq:ram} gives the two ramified factors.
\end{proof}

\subsection{The contribution of a finite prime}

The Chinese remainder theorem gives multiplicativity in $b$.
It follows from \eqref{eq:factor} that
\begin{equation}\label{eq:euler}
 Z_{m,\mu}(0,s)=\frac{\zeta(s-1)}{L(s,\chi_D)}
                     \prod_{\ell\mid N}F_\ell(\ell^{1-s}) .
\end{equation}
This is a product of the factors counting contacts with the
cusp. We separate the contribution of each prime by removing
the common factor $\zeta(s-1)/L(s,\chi_D)$ before differentiation.
In particular, with $F_\ell'$ denoting the polynomial
derivative, \eqref{eq:localderivative} gives
\begin{equation}\label{eq:localdegree}
 A_\mu(m)=\sum_{\ell\mid N}
  \left(-2 F_\ell'(1)\prod_{\substack{p\mid N\\p\ne\ell}}
                               F_p(1)\right)\log\ell .
\end{equation}

\begin{proof}[Proof of the finite formula in Theorem~\ref{thm:degree}]
The real Hilbert symbol $(-m,D)_\infty$ is $-1$, so by
reciprocity $\Diff(m)$ has odd cardinality. At unramified
primes the symbol is $\chi_D(\ell)^{\ord_\ell m}$.
Lemma~\ref{lem:factors} shows that all obstructing primes
divide $N$ and that $F_\ell(1)=0$ exactly at these primes.
Consequently the product in \eqref{eq:euler} vanishes at one.
Using $\zeta(0)=-1/2$ gives \eqref{eq:localdegree}. With
several obstructing primes every summand vanishes.

If $\Diff(m)=\{\ell\}$, the vanishing factor has a simple
zero. With $a=\ord_\ell N$ we have
\[
 \frac{F_\ell(T)}{1-T}=
 \begin{cases}
    1+T^2+\cdots+T^{a-1}&\ell\text{ inert},\\
    1+T+\cdots+T^{a-1}&\ell\text{ ramified}.
 \end{cases}
\]
Its value at one is $\nu_\ell(m)$. Each split $p\mid N$
contributes $1+\ord_p N$, each other inert prime contributes
one and each other ramified $p\mid N$ contributes two. The
product of the split factors is $R_F(N/\ell)$, since every
inert prime has even order in $N/\ell$. This proves
\eqref{eq:finitemain}.
\end{proof}

The lengths contributing to the vanishing factor can also
be read directly from the integral equations. For $\ell$
inert and obstructing, the largest possible $\ell$-adic
order of $b$ is $a$, and
$\ell^{-2j}G_{\ell^{2j}}=1$ for $0\le 2j<a$.
For $\ell$ ramified and obstructing the largest order is
$a-1$, and $\ell^{-j}G_{\ell^j}=1$ for $0\le j<a$.
In each case the displayed polynomial counts precisely
these normalised levels. At any nonempty level one may
take $b=\ell^j$, lift a residue $\nu$ and use the first
entry $(|\nu|^2+m)/b$. Thus the maximal orders are attained
on the original lattice. The factor $1+\ell^{-s}$ removed
at an inert prime accounts for the odd powers in its local
series. Formula \eqref{eq:localdegree} gives a nonnegative
finite degree even though the series in \eqref{eq:reglocal}
requires regularisation.

\section{Arithmetic modularity and the point Green function}\label{sec:modularity}

\subsection{The point Green function}

For $\Re r>1$ put $G_r(P,P')=e^{-r d(P,P')}/\sinh d(P,P')$
and set
\begin{equation}\label{eq:pointgreen}
 \Phi_{m,\mu}(P,s)=
   \sum_{\substack{X\in M_1+\mu\\Q(X)=-m}}
                  G_{2s-1}(P,P_X)\qquad(\Re s>1).
\end{equation}
Equation \eqref{eq:pointgreen} gives the symmetrised Green function of \cite[\S4.1]{HIPS}
with the factor $\pi$ removed.
The radial part of $\mathcal L_3+1$ is
$(\sinh d)^{-1}\partial_d^2\circ\sinh d$. The flux through a
small sphere at the origin is $-4\pi$, so
\begin{equation}\label{eq:green}
 (\mathcal L_3+1-r^2)\Phi_{m,\mu}(\cdot,(r+1)/2)
                 =-4\pi\,\delta_{Z(m,\mu)}
\end{equation}
as distributions for hyperbolic volume. On the quotient a
ball in a local chart has its integral divided by the order
of the chart group. Summing the local branches gives exactly
the weights of \eqref{eq:cycle}.

The Poincar\'e series of weight one is
\[
 F_{1,m,\mu}(\tau,s)=\frac1{\Gamma(2s)}
 \sum_{\gamma\in\Gamma_\infty\backslash\SL(\ZZ)}
 \left.\left(
 \frac{M_{-1/2,s-1/2}(4\pi mv)}{\sqrt{4\pi mv}}
       e(-mu)(\ve_\mu+\ve_{-\mu})\right)\right|_{1,\rho}\gamma ,
\]
where $M_{\alpha,\beta}$ denotes the Whittaker function.
By \cite[Lemma~3.3]{BG} the series continues meromorphically
to $\Re s>0$. It is regular at $1/2$, with value denoted by
$F_{1,m,\mu}$. This value is a harmonic Maass form with
principal part $q^{-m}(\ve_\mu+\ve_{-\mu})$, zero constant
coefficient and cuspidal shadow. It is orthogonal to the
cusp forms of its type.

In the unfolding of \eqref{eq:lift} the $u$-integral selects
$Q(X)=-m$. The Whittaker integral gives
\begin{equation}\label{eq:greenunfold}
 \Phi_{M_1,1}\big(F_{1,m,\mu}(\cdot,\bar s)\big)(P)
      =\frac{\Phi_{m,\mu}(P,s)}{4\sqrt m\,\Gamma(s+1/2)}
\end{equation}
by \cite[(3.10)]{BG}, first for $\Re s$ large and then by
continuation. In particular
$\Phi_{m,\mu}(P,1/2)$ is regular off the points. Its
constant term at infinity for $t>\sqrt m$ is
$\kappa_{m,\mu}t$ with
\begin{equation}\label{eq:kappa}
 \kappa_{m,\mu}=\frac{8\pi\sqrt m}{\sqrt{d_F}}Z_{m,\mu}'(0,1),
 \qquad A_\mu(m)=-\frac{h_D}{w_D\sqrt m}\kappa_{m,\mu}.
\end{equation}
In fact a point of height $h=\sqrt m/b$ contributes, after
summing its translates and taking the constant term,
\[
 \frac{4\pi th}{\sqrt{d_F}}
    \int_{|\log(t/h)|}^\infty e^{-(2s-1)r}\dd r
 =\frac{4\pi t^{2-2s}h^{2s}}{\sqrt{d_F}(2s-1)} .
\]
Here polar integration in the $z$-plane gives the element
$2\pi th\sinh r\,\dd r$, and $t>h$. Counting both signs and
using \eqref{eq:congruence} gives
$8\pi t^{2-2s}m^s Z_{m,\mu}(0,2s)/(\sqrt{d_F}(2s-1))$.
Continue as in \cite[(5.10)]{BG} and use
\eqref{eq:localderivative}. The same constant occurs at
every cusp by the local calculation of Section~\ref{sec:local}.

\subsection{Completion of the arithmetic degrees}

Put $K=K_1=\OO$. For the Eisenstein series
of \cite[\S2.2]{BY} and \cite[\S3]{Ehlen} we use the
normalisation
\begin{equation}\label{eq:incoherent}
 \widehat E_K(\tau,s)=
 \sum_{\gamma\in\Gamma_\infty\backslash\SL(\ZZ)}
       (v^{s/2}\ve_0)|_{1,\overline\rho_K}\gamma,\qquad
 \mathcal E_K(\tau)=\left.\partial_s\widehat E_K(\tau,s)\right|_{s=0}.
\end{equation}
The series vanishes at $s=0$. The lowering identity and
the Fourier expansion in \cite[(2.20)--(2.25)]{BY} give
\begin{equation}\label{eq:cmcompletion}
\begin{split}
 \xi_1\mathcal E_K&=E_K,\\
 \mathcal E_{K,\mu}(\tau)
 &=\sum_{\substack{m\ge0\\m\in\ZZ-Q(\mu)}}c_\mu^+(m,\mathcal E_K)q^m
    +\mathbf1_{\mu=0}\log v
   -\sum_{n>0}c_\mu(n,E_K)\beta_1(n,v)q^{-n}.
\end{split}
\end{equation}
Here $\beta_1(n,v)=\int_v^\infty e^{-4\pi nr}\dd r/r$ for
$n>0$. The form $E_K$ is the holomorphic Eisenstein series
of type $\rho_K$ with constant coefficient $\ve_0$. We write
$\xi_1 f=2\ii v\overline{\partial_{\bar\tau} f}$. The first
identity in \eqref{eq:cmcompletion} follows by differentiating
$\xi_1\widehat E_K(\cdot,\bar s)=sE_K(\cdot,s)/2$. The two
constant powers of the incoherent series cancel at zero,
and their derivatives give the displayed $\log v$.

\begin{proof}[Proof of the modularity in Theorem~\ref{thm:degree}]
Let $f=F_{1,m,\mu}$ or $E_K$ and write $c_\nu^+(n,f)$ for
the coefficients of its holomorphic part. The constant term of
the lift at infinity is, by \cite[(4.4)]{BG},
\begin{equation}\label{eq:liftconstant}
 \frac t4\left(\FP(\Theta_K^{(0)},f)
      +\overline{c_0^+(0,f)}
         \left(\log\frac{t^2}{4\pi}+\gamma_{\rm E}\right)\right).
\end{equation}
Here $t>\sqrt m$ for the first input, and $t>0$ for the
second. The zero orbit after Poisson summation gives
$\FP(\Theta_K^{(0)},f)=\FP\int_{\cF}
\pair{\Theta_K^{(0)}}f\,\dd u\dd v/v$. The other two signs
give the factor
$2\CT_{s=0}(\pi t^2)^{-s}\Gamma(s)\zeta(2s)$.

The difference $\Theta_K^{(0)}-E_K$ is cuspidal. We may
therefore replace $\Theta_K^{(0)}$ in this pairing by $E_K$.
For the Poincar\'e series this is the orthogonality above.
For the Eisenstein series it follows by unfolding against
a cusp form and continuing. The same argument gives
orthogonality of $\mathcal E_K$ to cusp forms of its type.
In both cases differentiation under the pairing near zero
is justified by exponential decay of the cusp form.

Apply Stokes' formula \cite[Appendix~A.3]{BMMF}
to the invariant differential
$\eta=\sum_\nu f_\nu\mathcal E_{K,\nu}\dd\tau$. We have
\[
 \dd\eta=-\left(\pair f{E_K}+
          \pair{\mathcal E_K}{\xi_1 f}\right)\frac{\dd u\dd v}{v},
 \qquad
 \FP\int_{\cF}\dd\eta
       =-\FP_T\int_{-1/2}^{1/2}\eta(u+\ii T).
\]
The second pairing integrates to zero since $\xi_1 f$ is
cuspidal or zero. The term in $\log T$ has zero finite part,
and the incomplete gamma terms in the constant Fourier
coefficient tend to zero. Thus
\[
 \overline{\FP(\Theta_K^{(0)},f)}=
    \sum_{\nu\in D_K}\sum_{j\le0}
         c_\nu^+(j,f)c_\nu^+(-j,\mathcal E_K).
\]
For the Poincar\'e series only the two polar terms contribute.
The components at $\mu$ and $-\mu$ agree. For $E_K$ only the
constant term contributes. The Eisenstein coefficients are
real, since conjugation combined with $\tau\mapsto-\bar\tau$
fixes the seeds and permutes the summands. Using
\eqref{eq:greenunfold}, \eqref{eq:liftconstant} and
\eqref{eq:heightconstant} we obtain
\[
 \kappa_{m,\mu}=2\sqrt m\,c_\mu^+(m,\mathcal E_K),\qquad
 c_0^+(0,\mathcal E_K)=4h_{\rm Fal}^*(E).
\]
Equation \eqref{eq:kappa} proves \eqref{eq:weightone}.
\end{proof}

Consequently the full arithmetic series has components
\begin{equation}\label{eq:full}
\begin{split}
 -\frac{2h_D}{w_D}\mathcal E_{K,\mu}(\tau)
 ={}&\sum_{m>0} A_\mu(m)q^m
     -\mathbf1_{\mu=0}\frac{2h_D}{w_D}
                  (4h_{\rm Fal}^*(E)+\log v)\\
    &+\frac2{w_D}\sum_{[I]}\sum_{n>0}
               c_\mu(n,\Theta_{K_I}^{(0)})\beta_1(n,v)q^{-n}.
\end{split}
\end{equation}
The last equality uses \eqref{eq:average}. Thus the positive
coefficients come from the integral contacts, the constant
from the height at a cusp, and the negative ones from the
translation lattices of the cusps. Modularity here is a
statement about the degrees. At odd discriminant
\cite[Theorem~4.29 and Corollary~4.32]{Ehlen} identify
$A_\mu(m)$ with twice the degree of $\mathcal Z(m,\OO,\mu)$
in the notation of that paper. The proof of \eqref{eq:full}
uses only the two unfoldings and the calculation on $Y$.

\subsection{The Green pairing and its boundary terms}

We compute \eqref{eq:energy} for real Green functions at the
central parameter. Suppose $f$ and $g$ satisfy
$(\mathcal L_3+1)f=(\mathcal L_3+1)g=0$ outside finitely
many points. In an orbifold chart at $P_0$ write
\[
 f(P)=\frac{a_{P_0}(f)}{\sinh d(P,P_0)}+f_{\rm sm}(P),\qquad
 \FP_{P_0}f=f_{\rm sm}(P_0),
\]
where $f_{\rm sm}$ is smooth. Use the same convention for $g$,
with coefficient zero at a regular point. Suppose also that
in each cusp $\mathfrak a$ the functions have polynomial growth.
Their constant terms are
\[
 f_{\mathfrak a,0}(t)=t\big(\alpha_{\mathfrak a}(f)
                   +\beta_{\mathfrak a}(f)\log t\big).
\]
The nonconstant Fourier terms and their first derivatives
decay exponentially. Indeed the zero coefficient solves
$(t\partial_t-1)^2 f_{\mathfrak a,0}=0$ and the other
coefficients are multiples of $tK_0(2\pi|\xi|t)$ for
indices $\xi$ of the Euclidean dual lattice. Polynomial
growth excludes the growing Bessel solution. Starting the
expansion at a fixed height gives uniform exponential
bounds at larger heights. These hypotheses hold for
$\mathcal H$ by \eqref{eq:epstein}, \eqref{eq:epsteinzero}
and Poisson summation, and for the point Green functions
by \cite[Theorem~1.1 and \S4]{BG}.

\begin{proposition}\label{prop:greenboundary}
Under these hypotheses the finite part exists and
\begin{equation}\label{eq:greenboundary}
 \pair fg_Y=
   \sum_{[P_0]}\frac{a_{P_0}(g)\,\FP_{P_0}f}
                      {|\Gamma_{P_0}|}
   +\frac{\sqrt{d_F}}{4\pi w_D}
        \sum_{\mathfrak a}\alpha_{\mathfrak a}(f)
                               \beta_{\mathfrak a}(g).
\end{equation}
\end{proposition}

\begin{proof}
Since $\mathcal L_3 g=-g$, integration by parts on
$Y_{\epsilon,T}$ changes the volume integral in \eqref{eq:energy}
to $\int_{\partial Y_{\epsilon,T}}f\partial_{\mathbf n}g\,
\dd\operatorname{area}$. At the upper boundary the subtraction
in \eqref{eq:energy} replaces $\partial_{\mathbf n}g$ by
$(T\partial_T-1)g$. The two boundary integrals evaluated in
Appendix~\ref{app:boundary}, divided by $4\pi$, give
\eqref{eq:greenboundary}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:energy}]
For $g=\Phi_{m,\mu}(\cdot,1/2)$ the coefficient $a_{P_0}(g)$
is the number of vectors of the shell above the chosen lift
of $P_0$. Division by $|\Gamma_{P_0}|$ gives the cycle
\eqref{eq:cycle}. All the $\beta_{\mathfrak a}(g)$ vanish
by \eqref{eq:kappa}. This gives the first identity and the
assertion about mutual evaluation. For $g=\mathcal H$ the
inner terms vanish and $\beta_{\mathfrak a}(\mathcal H)=1/2$.
Use \eqref{eq:heightconstant} in \eqref{eq:greenboundary}
with $f=\mathcal H$ and sum over the $h_D$ cusps.
\end{proof}

The choice of cusp coordinates matters in the self-pairing.
Replacing $t$ by $bt$ at one cusp and scaling $z$ by $b>0$
multiplies the Euclidean cell area by $b^2$. The new
coefficients are $(\alpha-\beta\log b)/b$ and $\beta/b$.
Thus the change in \eqref{eq:greenboundary} is
$-\sqrt{d_F}\,\beta_{\mathfrak a}(f)\beta_{\mathfrak a}(g)
\log b/(4\pi w_D)$ in our original coordinates. In
\eqref{eq:onegenus} all translation lattices have the same
covolume, fixing this scale. Pairings with a point Green
function are independent of it.

Symmetry gives a trace identity for any smooth $f$ as
above. Taking the point Green function first in
\eqref{eq:greenboundary} gives
\begin{equation}\label{eq:tracesmooth}
 Z(m,\mu)(f)=\frac{\sqrt{d_F}\,\kappa_{m,\mu}}{4\pi w_D}
        \sum_{\mathfrak a}\beta_{\mathfrak a}(f)
      =\frac{2}{h_D}\sum_{\mathfrak a}\beta_{\mathfrak a}(f)
                                  \,Z(m,\mu)(\mathcal H).
\end{equation}
By \eqref{eq:tracesmooth} the normalised traces of $f$ have the same weight one
completion, multiplied by $2\sum_{\mathfrak a}
\beta_{\mathfrak a}(f)/h_D$. In particular the traces of
cuspidal eigenfunctions at this parameter vanish, as in
\cite[Proposition~5.6]{BG}.

\section{Theta periods and intersections in the interior}

\subsection{A closed geodesic and a family of planes}

Use the notation of Theorem~\ref{thm:geodesic} and let $P_s$
parametrise the axis of $\gamma$ by arclength. Thus
$P_{s+a}=\gamma P_s$ for a positive period $a$. The plane
$U$ is anisotropic over $\QQ$. Indeed, if its two null lines
were rational, the translation would fix their primitive
generators up to sign, which precludes a nonzero translation
length. We may write
\[
 B_{P_s}=e_0\cosh s+e_1\sinh s,\qquad
 Q(e_0)=-1,\quad Q(e_1)=1,\quad(e_0,e_1)=0.
\]
For $\lambda\in M_1$ put $\lambda=\lambda_U+\lambda_{U^\perp}$.
If $\lambda_U=0$ the whole axis lies in the plane. Otherwise
$Q(\lambda_U)\ne0$. There is an isolated intersection exactly
when $r=Q(\lambda_U)>0$. In this case at the unique crossing
$s_0$ on the axis,
\begin{equation}\label{eq:angle}
 |(B_{P_s},\lambda)|=2\sqrt r\,|\sinh(s-s_0)|,\qquad
 |\sin\theta|=\sqrt{r/n}.
\end{equation}
Indeed $\lambda_U$ is a multiple of the unit tangent there.
The second identity follows by differentiating
\eqref{eq:distanceplane} at the crossing. Since $U^\perp$
is positive definite, $r\le n$.

Let $c$ be the positive generator of $(U_{\ZZ},\lambda)$.
For a primitive equation the quotient
$M_1'/(U_{\ZZ}+(\lambda^\perp\cap M_1'))$ is cyclic of order
$c$, by applying the linear form $\lambda$. In coordinates
on $\mathbf P(U_{\ZZ}\otimes\ZZ_\ell)$ the restricted equation
is $\ell^{\ord_\ell c}$ times a primitive linear form up
to a unit. Its divisor is the closure of the crossing point
plus $\ord_\ell c$ times the special fibre. Thus the finite
term measures the vertical part of the restriction.
At the crossing,
the orthogonal complement of the intersection ray in $V$
is a Euclidean tangent space. The determinant of addition
in \eqref{eq:localpair} is the sine of the angle of the
line and plane there. Thus the local terms defining
$\widehat I(C,D(n))$ are precisely those of the determinant
pairing. For a multiple of a primitive equation the extra
index is the content of that equation. Thus on the quotient
$\widehat I$ with the full stabiliser is the degree
\eqref{eq:topdegree} of the transverse product, using unit
normals and $k=0$, $f=0$. Here the cycle of the closed
geodesic is the family of distinct translates of its axis.
It is locally finite since a compact period meets only
finitely many translates of any given compact set.

In particular, with $X$ the positive primitive generator of
$U\cap\lambda^\perp$, \eqref{eq:detpair} gives the adjunction
formula for a single crossing
\begin{equation}\label{eq:adjunction}
 \log c-\log|\sin\theta|+h_{1,0}(P_X)
                       =h(U)+\log(2\sqrt n).
\end{equation}
It holds for a multiple as well, since $c$ and $\sqrt n$
scale together. It follows that the degree of the intersection
points for the tautological metric is
\[
 h_{1,0}(C\cap D(n))=
   \#(C\cap D(n))\big(h(U)+\log(2\sqrt n)\big)
                      -\widehat I(C,D(n)).
\]
Only the isolated branches enter both sides.

\begin{proof}[Proof of Theorem~\ref{thm:geodesic}]
The compact segment $0\le s\le a$ meets only finitely many
planes of norm $n$, since at a crossing the positive definite
majorant in \eqref{eq:major} has value $n$ on $\lambda$.
Use $0\le s<a$ for the count. An isolated branch occurs
once for each orbit of $\lambda$ under $\langle\gamma\rangle$
and change of sign. Each summand $\ord_\ell c$ counts the
positive integers $j$ with $(U_{\ZZ},\lambda)\subset\ell^j\ZZ$.
Using \eqref{eq:angle} proves \eqref{eq:geomain} and its
finiteness.

To compute the counts by a theta lift, put
\[
 M(k)=\{\lambda\in M_1:(U_{\ZZ},\lambda)\subset k\ZZ\}.
\]
For $\tau_j=u_j+\ii v_j$, $q_j=e(\tau_j)$, consider
\begin{equation}\label{eq:geotheta}
 \frac{\sqrt{v_1}}2\int_0^a
   \sum_{\lambda\in M(k)}
    q_1^{Q(\lambda_U)}q_2^{Q(\lambda_{U^\perp})}
        e^{-2\pi v_1 x_4(\lambda,P_s)^2}\dd s .
\end{equation}
This period is independent of the initial point of the
segment because $\gamma$ preserves $M(k)$ and the splitting.
It is also unchanged by simultaneous translation of the
axis, $\gamma$ and its lattice by $\Gamma$. At $k=1$ and
$\tau_1=\tau_2$ the assertion follows from \eqref{eq:lift}.

The orthogonal sum of $M(k)\cap U$ and $M(k)\cap U^\perp$
has finite index in $M(k)$. Splitting the sum in
\eqref{eq:geotheta} into its cosets gives a finite sum of
products of theta components for these two lattices. The
first has signature $(1,1)$, and its Siegel theta function
with factor $\sqrt{v_1}$ has weight zero. The second has
signature $(2,0)$ and its theta function has weight one.
Both assertions follow by Poisson summation, with the
finite Fourier transforms of the two discriminant modules.
On the kernels of the respective Weil actions this gives
the asserted scalar transformation laws. The majorants are
uniformly positive definite on a compact period, justifying
termwise integration and the transformation of the integral.

For $r>0$, unfold the terms of \eqref{eq:geotheta} with
$Q(\lambda_U)=r$ and $Q(\lambda_{U^\perp})=n-r$
along the axis. A nonzero translation fixes no nonzero
vector of $U$ up to sign. The two signs cancel the factor
$1/2$. For each orbit the integral of the Gaussian is
\[
 \int_{\RR} e^{-4\pi v_1 r\sinh^2 s}\dd s
                   =e^{2\pi v_1 r}K_0(2\pi v_1 r)
\]
by the integral for the modified Bessel function. Hence the
term of the indicated indices in \eqref{eq:geotheta} is
\begin{equation}\label{eq:periodfourier}
 N_C(n,r;k)\sqrt{v_1}\,K_0(2\pi v_1 r)
                         e(ru_1)q_2^{n-r}.
\end{equation}
This proves the coefficient formula.
\end{proof}

If $r<0$ the hyperbolic sine in the Gaussian is replaced by
a hyperbolic cosine and the Bessel argument uses $|r|$.
These branches miss the axis. At $r=0$ only
$\lambda_U=0$ occurs. The contribution of the planes containing
the geodesic, together with the zero vector, is
\[
 \frac{a\sqrt{v_1}}2\sum_{\lambda\in M_1\cap U^\perp}
                                      q_2^{Q(\lambda)} .
\]
It is independent of $k$. The modular period includes these
terms, whereas \eqref{eq:geomain} uses only its positive $r$
terms.

For the geodesic with its full stabiliser $\Gamma_U$ divide
the intersection sum by $[\Gamma_U:\langle\gamma\rangle]$.
This index is finite since the restriction to the axis has
discrete image and finite kernel. The resulting sum is
independent of the period. In fact the isolated branches
modulo $\Gamma_U$ have finite stabilisers, and the orbit
formula in Section~\ref{sec:cycles} gives exactly their
reciprocal orders. This accounts for elliptic points and
for elements reversing the axis.

\subsection{A point and a geodesic plane}

Let $n$ be a positive integer and take all $\lambda\in M_1$
of norm $n$. We count both orientations and write
$\Gamma_\lambda$ for the stabiliser of the vector. For
$\Re r>1$ the lift of \cite[Theorem~7.3]{BG} is given, up
to the factor in \cite[(7.11)]{BG}, by
\begin{equation}\label{eq:plane}
 \Phi^+_{n,0}(P,(r+1)/2)=
      \sum_{\substack{\lambda\in M_1\\Q(\lambda)=n}}
       \frac{e^{-r|\sigma_\lambda(P)|}}{\cosh\sigma_\lambda(P)} .
\end{equation}
It continues to $\Re r>-1$ with at most a simple pole at
$r=0$. The derivative of the central family occurs in the
lift of a harmonic Maass form with weakly holomorphic shadow.
On a plane the summand is continuous and its normal derivative
has jump $-2r$. This differs from the logarithm of the norm
of the linear equation in \eqref{eq:sectdegree}.

For fixed $m,\mu,n$ put
\begin{align*}
 B(r)&=Z(m,\mu)\big(\Phi^+_{n,0}(\cdot,(r+1)/2)\big),\\
 B^\circ(r)&=B(r)-
   \sum_{[X]\in Z(m,\mu)}
      \frac{\#\{\lambda\in M_1\cap X^\perp:Q(\lambda)=n\}}
           {|\Gamma_X|}.
\end{align*}
Here and below a sum over $[X]\in Z(m,\mu)$ runs over the
marked orbits in \eqref{eq:cycle} once. The subtraction removes
the incident planes. The subtracted quantity is the ternary
representation number of Section~\ref{sec:cycles}, summed
with the indicated weights. Define the sum of the finite
intersection terms for the proper pairs by
\begin{equation}\label{eq:finiteplane}
 J(r)=\sum_{\substack{[(X,\lambda)]\\(X,\lambda)\ne0}}
  \frac{e^{-r|\sigma_\lambda(P_X)|}}
       {|\Gamma_{X,\lambda}|\cosh\sigma_\lambda(P_X)}
          \sum_{\ell}\ord_\ell |(X,\lambda)|\log\ell .
\end{equation}
The simultaneous orbits have $X\in M_1+\mu$, $Q(X)=-m$,
$\lambda\in M_1$ and $Q(\lambda)=n$.

\begin{theorem}\label{thm:period}
For $\Re r>1$ one has
\begin{align}
 \sum_{[\lambda]}\int_{\Gamma_\lambda\backslash D_\lambda}
       \Phi_{m,\mu}(P,(r+1)/2)\dd\operatorname{area}(P)
        &=\frac{2\pi}{r}B(r),\label{eq:period}\\
 J(r)&=\tfrac12\log(mn)B^\circ(r)
     -(B^\circ)'(r)-\sum_{j\ge1}\frac{B^\circ(r+2j)}{j}.
       \label{eq:planeindex}
\end{align}
Both expressions continue meromorphically to $\Re r>-1$.
In particular
\begin{equation}\label{eq:periodfp}
\begin{split}
 \CT_{r=0}J(r)&+\frac1{2\pi}\CT_{r=0}
  \sum_{[\lambda]}\int_{\Gamma_\lambda\backslash D_\lambda}
       \Phi_{m,\mu}(P,(r+1)/2)\dd\operatorname{area}(P)\\
 &=\tfrac12\log(mn)\CT_{r=0}B^\circ(r)
                            -\sum_{j\ge1}\frac{B^\circ(2j)}j .
\end{split}
\end{equation}
Here $\CT_{r=0}$ denotes the Laurent constant of the whole
expression that follows it.
\end{theorem}

\begin{proof}
For a single plane let $\sigma=|\sigma_\lambda(P_X)|$ and
let $u$ denote distance within the plane from the foot of
the perpendicular. The hyperbolic right triangle gives
$\cosh d(P,P_X)=\cosh\sigma\cosh u$. Hence
\[
 \int_{D_\lambda}G_r(P,P_X)\dd\operatorname{area}(P)
   =\frac{2\pi}{\cosh\sigma}\int_\sigma^\infty e^{-r a}\dd a
   =\frac{2\pi e^{-r\sigma}}{r\cosh\sigma}.
\]
This includes $\sigma=0$ since a simple pole in distance is
integrable on a surface. Unfold first under $\Gamma_\lambda$
and then group the simultaneous orbits according to $X$.
The stabiliser of the pair is finite. Applying the same
calculation at $\Re r$ gives absolute convergence by
\eqref{eq:plane}, and proves \eqref{eq:period}.

For a proper pair, \eqref{eq:distanceplane} gives the integer
\[
 |(X,\lambda)|=2\sqrt{mn}\sinh\sigma
           =\sqrt{mn}\,e^\sigma(1-e^{-2\sigma}).
\]
Taking logarithms, the linear term in $\sigma$ differentiates
the kernel with a minus sign, while the last term gives the
shifted series in \eqref{eq:planeindex}. One may differentiate
on compact subsets of $\Re r>1$ by domination at a slightly
smaller real parameter. The inequality
$\sigma\ge\operatorname{arsinh}(1/(2\sqrt{mn}))$ shows that
the shifts decay geometrically, locally uniformly for
$\Re r>-1$, by comparison with the absolutely convergent
first shift. This gives continuation, including for the
finite term alone. Since $B-B^\circ$ is constant, we have
$\CT_{r=0}(B^\circ)'(r)=\CT_{r=0}(B(r)/r)$. Both are
the coefficient of $r$ in $B(r)$. This proves \eqref{eq:periodfp}.
\end{proof}

For proper pairs the sum with the same kernel and the
archimedean term of \eqref{eq:sectdegree} is
$\tfrac12\log m\,B^\circ(r)-J(r)$. For an incident plane
restriction of the metrised line adds $\tfrac12\log m$
per marked pair. Thus the complete degree, including the
incident planes, is $\tfrac12\log m\,B(r)$. In particular
the term removed from \eqref{eq:finiteplane} must be retained
in the period \eqref{eq:period}.

The same argument works for $\lambda\in M_1+\nu$ of positive
norm $n$. To keep integral equations use $a\lambda$ with
$a$ the order of $\nu$ in $D_{M_1}$. In \eqref{eq:planeindex}
the constant $\tfrac12\log(mn)$ becomes
$\tfrac12\log(mn)+\log a$ and the plane lift has component
$\nu$. The distances are unchanged.

\subsection{Two points and the lattice of their geodesic}

Let $X,X'\in M_1'$ be definite of determinants $m,m'$ with
$P_X\ne P_{X'}$. The plane $W=\QQ X+\QQ X'$ has signature
$(1,1)$ and defines the geodesic through the two points.
Use the determinant height \eqref{eq:detheight} of the
saturated lattice $W_{\ZZ}=W\cap M_1'$ and write
$c(X,X')=[W_{\ZZ}:\ZZ X+\ZZ X']$.

For primitive $X,X'$ the order of $c(X,X')$ at $\ell$ is
the length of coincidence of the two projective lines over
$\ZZ_\ell$. Indeed choose coordinates with $X$ the first
basis vector. The other three coordinates of $X'$ generate
the ideal of coincidence, which is also the ideal of the
two by two minors of the pair. Its order is the length of
the saturation quotient. For marked multiples the two
additional orders are included in $c(X,X')$. For two negative lines the determinant $J$ in
\eqref{eq:localpair} is $\sinh d(P_X,P_{X'})$. Including
the indices of any markings in \eqref{eq:detpair} gives
\begin{equation}\label{eq:geoheight}
 \sum_\ell\ord_\ell c(X,X')\log\ell+h(W)
       =\tfrac12\log(mm')+\log\sinh d(P_X,P_{X'}).
\end{equation}
In particular the central kernel is
\[
 G_0(P_X,P_{X'})=\frac{\sqrt{mm'}\,e^{-h(W)}}{c(X,X')}.
\]
This is a formula for marked lifts of the pair. Distinct
relative positions in the quotient must be summed.

\begin{proposition}\label{prop:pointpair}
For $\Re r>1$ put
\begin{equation}\label{eq:pair}
 S(r)=\sum_{\substack{[(X,X')]\\P_X\ne P_{X'}}}
      \frac{G_r(P_X,P_{X'})}{|\Gamma_{X,X'}|},
 \qquad X\in Z(m,\mu),\quad X'\in Z(m',\mu'),
\end{equation}
where the sum is over simultaneous orbits of vectors and
$P_X\ne P_{X'}$ is imposed upstairs in $\HH_3$.
It continues meromorphically to $\Re r>-1$ and is regular
at zero. Its central value is symmetric and is given by
\begin{equation}\label{eq:fp}
 S(0)=\sum_{[X]\in Z(m,\mu)}
 \frac{\FP_{P_X}\Phi_{m',\mu'}(\cdot,1/2)}{|\Gamma_X|},
\end{equation}
where at $P_X$ we subtract $a_X/d(P,P_X)$ before taking
the limit. Here $a_X$ counts vectors $X'$ of the second shell at
$P_X$ before dividing by stabilisers. Moreover the sum
\eqref{eq:pair} with each term multiplied by
$\log c(X,X')+h(W)$ equals
\begin{equation}\label{eq:pairshift}
 \log(\sqrt{mm'}/2)S(r)-S'(r)-
                       \sum_{j\ge1}\frac{S(r+2j)}{j}.
\end{equation}
This sum also continues to a regular value at zero.
\end{proposition}

\begin{proof}
For fixed $X$, the sum over the second shell away from $P_X$
is absolutely convergent for $\Re r>1$. By the majorant, only
finitely many terms meet a compact ball. The action of
$\Gamma_X$ on these vectors gives the weights of
\eqref{eq:pair}. For $P$ near $P_X$ subtract
$a_XG_r(P,P_X)$ before evaluating the second Green function
at $P_X$. The remainder is smooth by the local Green equation
\eqref{eq:green}. More explicitly, choose a small ball
containing no other point of the second shell. The local
subtraction removes the entire source. The continued lift
is meromorphic there as a distribution by the local
subtraction in \cite[\S3]{BG}, so elliptic regularity gives
meromorphic continuation of the smooth remainder. It is
regular at $r=0$ by \eqref{eq:greenunfold}. Since
$G_r=1/d-r+O(d)$ at the centre, this evaluation gives
\eqref{eq:fp} at zero. For general $r$ subtracting only
$1/d$ would change the answer by $-r a_X$ at that point.
Interchanging the two markings in the initial half-plane
proves symmetry by continuation.

Finally $\sinh d=e^d(1-e^{-2d})/2$. Insert this into
\eqref{eq:geoheight} and expand the logarithm. Proper pairs
have a uniform positive lower bound on $d$, since there are
finitely many first orbits and the second shell is locally
finite. Thus the shifted sum converges normally on compact
subsets of $\Re r>-1$, as in \eqref{eq:planeindex}. This
proves \eqref{eq:pairshift}.
\end{proof}

By Proposition~\ref{prop:greenboundary} the value in
\eqref{eq:fp} is precisely
$\pair{\Phi_{m,\mu}(\cdot,1/2)}{\Phi_{m',\mu'}(\cdot,1/2)}_Y$.
This gives the pairing on finite sums of the point cycles.
In \eqref{eq:pairshift} the finite index occurs together with
the determinant of the geodesic lattice. The continuation
proved there is for their sum.

\section{Examples}

\subsection{Intersections over the Gaussian integers}

Take $F=\QQ(\ii)$ and $P=(0,1)$. The lines generated by
$(1,0)^{\rm t}$ and $(1,1+\ii)^{\rm t}$ coincide modulo
$1+\ii$ and separate modulo $(1+\ii)^2$. Their coordinate
ideals are trivial. The finite contribution in
\eqref{eq:linepair} is $\tfrac12\log2$. The sine of the angle
is $\sqrt{2/3}$, so the distance term is
$\tfrac12\log(3/2)$. The intersection is $\tfrac12\log3$.

In $M_1$ take the four planes with normals
\[
 \lambda_1=\mat100{-1},\qquad
 \lambda_2=\mat0110,\qquad
 \lambda_3=\mat0{\ii}{-\ii}0,\qquad
 \lambda_4=1_2+2\lambda_3 ,
\]
where $1_2$ is the identity matrix. In the coordinates
$X=\mat a{(b+\ii d)/2}{(b-\ii d)/2}c$ on $M_1'$ the equations
are $a-c,b,d,-a-c+2d$. The first three meet at $1_2$
with index one. The fourth restricts to $-2$. Thus the
finite intersection is $\log2$. Its real term in
\eqref{eq:sectdegree} is $-\log2$, since $m=1$.
The same four equations in the order $1,2,4,3$ give the
intermediate point $X'=1_2+\lambda_3/2$ of determinant
$3/4$. The first three equations now have index two and
$(X',\lambda_3)=1$. This is the transfer of the length at
two in \eqref{eq:four}.

The geodesic through $1_2$ and $X'$ has saturated basis
$1_2,\lambda_3/2$ and determinant height $-\log2$. Its
two marked points are at distance $\tfrac12\log3$.
In the same geodesic take $X''=3\cdot1_2+\lambda_3$, of
determinant eight. The primitive lines of $1_2$ and $X''$
coincide modulo two and their saturation index is two.
Consequently \eqref{eq:geoheight} gives
$G_0(P_{1_2},P_{X''})=\sqrt8$.

For a pair of skew geodesics take $U$ the diagonal matrices
and $W$ spanned by $X''$ and $\lambda_2/2$. The latter two
matrices form a saturated basis, since the diagonal entry
and twice the imaginary part of the off-diagonal entry
of $X''$ are coprime. Their images modulo the diagonal
lattice have index two. The common perpendicular runs from
$P_{1_2}$ to $P_{X''}$. The two tangents are perpendicular
after transport, being in the directions $\lambda_1$ and
$\lambda_2$. Thus $\sinh a=1/\sqrt8$ and
\eqref{eq:skew} gives
\[
 \log2-\log(1/\sqrt8)=
       -\log2+\tfrac12\log2+\log8=\tfrac52\log2 ,
\]
where the terms on the right are $h(U),h(W),-h(V)$.

\subsection{Triple intersections of planes}

Take the transverse product $D(1)\cdot D(1)\cdot D(1)$ on
the Gaussian threefold. It counts ordered triples of branches,
each plane being unoriented. Write $Z$ for the underlying
orbifold zero-cycle, forgetting the local entries of
\eqref{eq:product}. In the notation of \eqref{eq:cycle} its
decomposition is
\begin{equation}\label{eq:cube}
 Z=3Z(1,0)+9Z(3/4,1/2)+9Z(3/4,\ii/2)
                  +48Z(1/2,(1+\ii)/2).
\end{equation}
We give the computation, including the stabilisers.

The Gram matrix of three transverse normals has diagonal
entries two and off-diagonal entries $a,b,c$ in
$\{0,\pm1\}$. Its determinant
$8-2(a^2+b^2+c^2)+2abc$ is positive and hence is $8,6$ or
$4$. By \eqref{eq:triple} this is $8m$ times a square,
where $m$ is the determinant of the primitive point vector.
Since $4m$ is integral and $m=1/4$ would require a sum of
two squares congruent to three modulo four, the index
is always one. The possible determinants are $1,3/4,1/2$.
For a vector divisible by $j$ we would have $j^2\mid4m$.
The same obstruction at $m=1/4$ therefore excludes
imprimitive vectors in all three shells.

Each admissible class has one positive representative
up to $\Gamma$, of the form
\[
 X_\nu=\mat1\nu{\bar\nu}1,\qquad
 \nu=0,\quad\tfrac12,\quad\tfrac{\ii}2,\quad\tfrac{1+\ii}2.
\]
Indeed, extend a shortest vector to a basis of determinant
one and reduce the off-diagonal entry modulo the first
diagonal entry $a$. The second diagonal entry is at least
$a$ and the squared covering radius of $\OO$ is $1/2$.
Thus $1\ge m\ge a^2/2$ and $a=1$. Translation gives the
stated list. A vector $(b,c)^{\rm t}$ of norm one for
$X_\nu$ satisfies $|b+\nu c|^2+m|c|^2=1$. Each extends
uniquely to an isometry of determinant one. In fact it is
primitive by minimality, and the second column can be
translated uniquely to match the off-diagonal entry, whose
class is fixed by $\Gamma$. The determinant fixes the
remaining entry. For $|c|^2=0,1,2$ the numbers of vectors
are $4,4,0$ at $m=1$, $4,8,0$ at $m=3/4$ and $4,16,4$
at $m=1/2$. Dividing by two gives the effective stabilisers,
including the order twelve in \cite[Example~4.14]{HIPS}.

Write $\lambda=\mat a{b+\ii d}{b-\ii d}c$ and eliminate $c$
by $(X_\nu,\lambda)=0$. Exchange $b,d$ for $\nu=\ii/2$.
The last column counts independent ordered triples up to signs.
\[
\begin{array}{c|c|c|c|c}
 m& Q|_{K_{X_\nu}}&|\Gamma_{X_\nu}|&
                  \text{planes}&\text{triples}\\ \hline
 1&a^2+b^2+d^2&4&3&6\\
 3/4&a^2-ab+b^2+d^2&6&4&18\\
 1/2&a^2-ab-ad+b^2+d^2&12&6&96
\end{array}
\]
The first row counts the permutations of the coordinate
axes. In the second one chooses two of the three directions
of the binary form and the remaining axis. The last form is
half the squared length of $(b,a-b,d-a,-d)$, which ranges
over the integral vectors of coordinate sum zero. The six
directions of norm one are the differences of coordinate
vectors, indexed by the edges on four vertices. Of the
$\binom63$ sets of three edges precisely the four triangles
are dependent, giving $16\cdot 6$ triples.

Both signs occur in each point cycle. The coefficients of
\eqref{eq:cube} are therefore half the numbers in the last
column. The mass of $Z$ is $6/4+2\cdot18/6+96/12=31/2$.
The finite entries vanish, and with unit normals the sum
at infinity is $3\log(4/3)+4\log2$ by \eqref{eq:tripleplaces}.
This cancels the sum of the tautological heights.
With the metric of the linear equations,
\eqref{eq:metrisedtriple} gives degree $-(31/2)\log8$
for $k=1$ and $f=0$.

The change in this last degree on replacing $f=0$ by
$f=\mathcal H$ is a Green pairing on $Y$. Indeed, let
$\Phi_Z$ be the same linear combination as in \eqref{eq:cube}
of the point Green functions at $s=1/2$. For $m=1,3/4,1/2$
the vanishing local factors in \eqref{eq:factor} are
$1-T^2$ at two, $1-T$ at three and $1-T$ at two,
respectively. The corresponding $A_\mu(m)$ are $4\log2$,
$2\log3$ and $2\log2$. Thus Theorem~\ref{thm:energy} gives
\begin{equation}\label{eq:cubegreen}
 \pair{\mathcal H}{\Phi_Z}_Y=Z(\mathcal H)
   =-\frac{3+12\sqrt2}{\pi}\log2
                  -\frac{9\sqrt3}{2\pi}\log3 .
\end{equation}
In particular the heights of the individual points used below
are
\[
 \mathcal H(P_{1_2})=-\frac2\pi\log2,\qquad
 \mathcal H(P_{X_{(1+\ii)/2}})=-\frac{3\sqrt2}{2\pi}\log2.
\]

For a nonzero finite contribution take
$D(1)\cdot D(1)\cdot D(2)$. If the index exceeds one,
\eqref{eq:triple} and the bound on the Gram determinant give
\[
 16\ge\det G=8m\operatorname{ind}(\boldsymbol\lambda)^2
      \ge 8\cdot\tfrac12\cdot 2^2=16 .
\]
Thus $m=1/2$, the index is two and the three normals are
orthogonal. In the last row of the table an ordered pair of
orthogonal roots up to sign corresponds to two disjoint
edges. There are six choices. The remaining norm two
direction is unique, represented after a permutation by
$(1,1,-1,-1)$. These are precisely the triples detected
by \eqref{eq:triplecong} at two for $a=1$, with the eight
choices of signs identified. The total finite contribution
on $Y$ is $(6/12)\log2=\tfrac12\log2$, supported at the
single point $P_{X_{(1+\ii)/2}}$.

\subsection{A closed geodesic over the Gaussian field}

With the preceding matrices take $U$ spanned by $1_2$ and
$\lambda_2+\lambda_3$. The lattice $U_{\ZZ}$ has basis
$1_2,(\lambda_2+\lambda_3)/2$. Along the axis put
\[
 B_{P_s}=1_2\cosh s+\frac{\lambda_2+\lambda_3}{\sqrt2}\sinh s .
\]
The element $\gamma=\ii(1_2+\lambda_2+\lambda_3)$ has
determinant one and translates by $a=\log(3+2\sqrt2)$,
as is seen by multiplying the matrices. Take
$-a/2\le s<a/2$, so $-1/\sqrt2\le\tanh s<1/\sqrt2$.

For an integral plane of norm $n$ write its normal as
$\lambda=\mat b{h+\ii l}{h-\ii l}c$. Its equation on
the axis is
\[
 (b+c)\cosh s=\sqrt2(h+l)\sinh s.
\]
At an isolated crossing choose the sign so $h+l>0$.
Put $p=h+l$ and $j=b+c$. The squared norm of the projection
onto $U$ is $r=(2p^2-j^2)/4$, and the finite index is
$\gcd(p,j)$. The conditions are
\begin{equation}\label{eq:gaussrep}
 -p\le j<p,\qquad
 (2p^2-j^2)+2(h-l)^2+(b-c)^2=4n .
\end{equation}

\begin{proposition}\label{prop:gauss}
Write $R_8(d)$ for the number of integral ideals of norm
$d$ in $\QQ(\sqrt2)$, extended by zero off the positive
integers, and $r_{-8}(t)=\#\{(A,B)\in\ZZ^2:A^2+2B^2=t\}$.
Then
\begin{equation}\label{eq:gausscount}
 N_C(n,d/4;k)=R_8(d/k^2)\,r_{-8}(4n-d)\qquad(1\le d\le4n).
\end{equation}
The arithmetic intersection along the period is
\begin{equation}\label{eq:gausssum}
 \sum_{d=1}^{4n} r_{-8}(4n-d)
 \left(\frac12 R_8(d)\log\frac{4n}d+
     \sum_{\ell^{2a}\mid d,\ a\ge1}R_8(d/\ell^{2a})\log\ell\right),
\end{equation}
where $\ell$ runs over primes.
\end{proposition}

\begin{proof}
Put $d=2p^2-j^2>0$. The element $j+p\sqrt2$ has norm
$-d$ and is positive at the chosen real embedding.
Multiplication by $3+2\sqrt2$ takes $(j,p)$ to
$(3j+4p,2j+3p)$, precisely the action of $\gamma$ on the
two coordinates. Each ideal of norm $d$ has a generator
of norm $-d$ positive at this embedding. Indeed
$\ZZ[\sqrt2]$ is norm Euclidean by rounding both coordinates,
and $1+\sqrt2$ has norm $-1$. The totally positive units
are generated by $3+2\sqrt2$, the least such unit greater
than one. The interval in \eqref{eq:gaussrep} thus gives
one generator per ideal. Divisibility of $p,j$ by $k$
means divisibility of the ideal by $(k)$, giving $R_8(d/k^2)$.

For each generator we may take any representation of
$4n-d$ by $(b-c)^2+2(h-l)^2$. The parity conditions for
recovering $b,c,h,l$ hold automatically. Reduction modulo
two gives $b-c\equiv j\bmod2$, and reduction modulo four
then gives $h-l\equiv p\bmod2$. This proves
\eqref{eq:gausscount}. Substitution into \eqref{eq:geomain}
proves \eqref{eq:gausssum}.
\end{proof}

For $n=1$ we have $1\le p\le2$. For $p=1,j=-1$ both differences are
$\pm1$, giving four planes. For $p=1,j=0$ only $h-l=\pm1$
is free. For $p=2$ one must have $j=-2$ and both differences
zero. The complete list of contributions is
\[
\begin{array}{c|c|c|c|c}
 (p,j)&\text{branches}&r&\text{finite term per branch}
                      &\text{real term per branch}\\ \hline
 (1,-1)&4&1/4&0&\log2\\
 (1,0)&2&1/2&0&\tfrac12\log2\\
 (2,-2)&1&1&\log2&0
\end{array}
\]
The last branch is detected by the period of $M(2)$.
It is the only one contributing at a finite prime.
Equation \eqref{eq:geomain} gives $\widehat I(C,D(1))=6\log2$.
Since $h(U)=-\tfrac12\log2$, the degree of the seven points
in \eqref{eq:adjunction} is $-\tfrac52\log2$.

The lift gives a second height of the same intersection.
The primitive generator at a crossing is
$(p\,1_2+j(\lambda_2+\lambda_3)/2)/\gcd(p,j)$.
Five branches thus give the class of determinant $1/2$
and two give $1_2$. The preceding evaluations yield
\[
 h_{0,\mathcal H}(C\cap D(1))=
     -\frac{15\sqrt2+8}{2\pi}\log2 .
\]

To pass to the quotient, the image of $1_2$ under any
translation in $\Gamma_U$ is $b1_2+c(\lambda_2+\lambda_3)$
with integers $b,c$ satisfying $b^2-2c^2=1$, $b>0$.
The least possible $b>1$ is three, attained by $\gamma$.
The stabiliser of $1_2$ consists of determinant-one monomial
matrices with unit entries modulo $\{\pm1\}$. Among these,
only the identity and $\operatorname{diag}(\ii,-\ii)$ preserve
the axis. The latter reverses it. Hence the full stabiliser
has index two over $\langle\gamma\rangle$, and the arithmetic
intersection on the unoriented orbifold geodesic is $3\log2$.

For $n=2$ formula \eqref{eq:gausscount} gives $4,2,4,1$
branches for $d=2,4,7,8$, respectively. Precisely the
branches at $d=4,8$ have index two. Thus
\eqref{eq:gausssum} gives $14\log2-2\log7$ on the period
and $7\log2-\log7$ on the quotient.

\subsection{A height and an infinite product}

For $D=-7$ a fundamental parallelogram of $\OO$ splits
into two triangles congruent to the one with vertices
$0,1,(1+\sqrt{-7})/2$, of circumradius $2/\sqrt7$.
Thus the norm is Euclidean. At $m=1$, $\mu=0$ reduce
as above with first entry $a$ and off-diagonal entry
$b$. Then $1\ge a^2-|b|^2\ge3a^2/7$, so $a=1$, $b=0$.
The identity has effective stabiliser of order two, given
by the signed permutations of determinant one modulo sign.
Since $F_7(T)=1-T$ and $A_0(1)=2\log7$, Theorem~\ref{thm:energy}
gives
\begin{equation}\label{eq:heightseven}
 \pair{\mathcal H}{\Phi_{1,0}(\cdot,1/2)}_Y
     =\mathcal H((0,1))=-\frac{\sqrt7}{4\pi}\log7 .
\end{equation}
The product of \cite[(1.4)]{BG} for the input $E_K$ is
\[
 \Psi_1(z,t)=\prod_{0\ne\nu\in K'}
 \left(1-e(\tr(\bar\nu z))e^{-4\pi t|\nu|}\right)^{
                                   c_\nu(|\nu|^2,E_K)/|\nu|}.
\]
The subscript is taken modulo $K$. The logarithms converge
normally for $t>0$ by the polynomial bound on the coefficients.
The inverse Abel integral \cite[(5.4)]{BG} reads
\[
 \mathcal H(P)=\mathcal H_0(t)+\frac1{4\pi}
    \int_0^\infty\log\left|
      \frac{\Psi_1(z,t\sqrt{1+r^{-2}})}{\Psi_1(z,t)}\right|\dd r .
\]
Thus \eqref{eq:heightseven} and Theorem~\ref{thm:intrinsic}
give the height for $D=-7$ as
\[
 h_{\rm Fal}^*(E)=\frac{\log(4\pi)-\gamma_{\rm E}}4
   -\frac{\sqrt7\log7}{4\pi}
   -\frac1{4\pi}\int_0^\infty
       \log\left|\frac{\Psi_1(0,\sqrt{1+r^{-2}})}{\Psi_1(0,1)}
             \right|\dd r .
\]

\subsection{Inert and ramified primes}

For $D=-23$ the first inert prime is $5$. Take
$\mu=8/\sqrt{-23}+\OO$, $m=5/23$. Then $N=5$,
$F_5(T)=1-T$ and $A_\mu(m)=2\log5$. Since $h_D=3$,
\eqref{eq:kappa} gives
$\kappa_{5/23,\mu}=-4\sqrt{5/23}\log5/3$.
Let $\alpha>1$ be the real root of $\alpha^3-\alpha-1=0$.
For a nontrivial ideal class character the Hecke translate
at $5$ of the harmonic Maass form of Duke and Li \cite{DL}
has lift
\[
 -\frac{3\log\alpha}{4\sqrt{5/23}}\,\Phi_{5/23,\mu}(P,1/2)
\]
by \cite[(8.3)]{BG}. Its constant term above $\sqrt{5/23}$
is $t\log5\log\alpha$. Here $\log5$ is the contribution
of the inert prime to the cusp intersection.

For $D=-15$, $m=1$ and $\mu=0$ the symbols $(-1,-15)_3$
and $(-1,-15)_5$ are $-1$ and $1$. Thus $F_3(T)=1-T$ and
$F_5(T)=1+T$. The second factor doubles the degree, giving
$A_0(1)=4\log3$ and
$Z(1,0)(\mathcal H)=-\sqrt{15}\log3/(2\pi)$.

For $D=-84$ the factors at $2,3,7$ are $1-T^2,1-T,1-T$.
Hence $Z_{1,0}(0,s)$ has a triple zero at one and
$Z(1,0)(\mathcal H)=0$, though the cycle contains the
identity matrix.

\appendix
\section{Finite parts on the Bianchi threefold}\label{app:boundary}

We compute the boundary terms in \eqref{eq:energy} under the
hypotheses of Proposition~\ref{prop:greenboundary}. We use a
separate radius at each point and a separate height at each
cusp. The neighbourhoods are disjoint, so the boundary
integrals add. We may set the radii equal and the heights
equal after computing the individual terms.

At $P_0$ work first in the full ball, with $r=d(P,P_0)$.
Since $1/\sinh r=1/r+O(r)$, the constant in the spherical
mean of $f$ is
\[
 \FP_{P_0}f=\lim_{P\to P_0}
          \left(f(P)-\frac{a_{P_0}(f)}{d(P,P_0)}\right).
\]
The outward unit normal to the punctured domain is
$-\partial_r$. On the sphere $r=\epsilon$ we have
\[
 -\partial_r g
  =a_{P_0}(g)\frac{\cosh\epsilon}{\sinh^2\epsilon}+O(1),
 \qquad
 \dd\operatorname{area}=\sinh^2\epsilon\,\dd\omega ,
\]
where $\dd\omega$ is area on the unit sphere. Multiplying
by $f$ and dividing by the order of the chart group gives
\[
 \int_{r=\epsilon} f\partial_{\mathbf n}g\,\dd\operatorname{area}
  =\frac{4\pi a_{P_0}(g)}{|\Gamma_{P_0}|}
      \left(\frac{a_{P_0}(f)}{\epsilon}+\FP_{P_0}f\right)
    +O(\epsilon).
\]
Thus $\FP_\epsilon$ removes a single inverse power when
both functions have a pole. There is no extra constant from
the product of their singular parts.

At a cusp $\mathfrak a$ the Euclidean area of the translation
cell is $\sqrt{d_F}/2$ and the rotation group has order $w_D/2$.
The hyperbolic area at height $T$ is therefore
$\sqrt{d_F}/(w_D T^2)$. The nonconstant modes and their first
derivatives decay exponentially. Since $T\partial_T-1$ kills
$T$ and sends $T\log T$ to $T$, we obtain
\[
 \int_{\partial_TY_{\mathfrak a}} f(T\partial_T-1)g\,
         \dd\operatorname{area}
  =\frac{\sqrt{d_F}}{w_D}
   \big(\alpha_{\mathfrak a}(f)+\beta_{\mathfrak a}(f)\log T\big)
                  \beta_{\mathfrak a}(g)+o(1).
\]
Here $\partial_TY_{\mathfrak a}$ is the part of $\partial_TY$
at this cusp. Taking $\FP_T$ drops the logarithm and gives the
cusp term of \eqref{eq:greenboundary} after division by $4\pi$.
\end{document}